\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage[margin=1in]{geometry}
\usepackage{booktabs,array,longtable,needspace,listings}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\theoremstyle{remark}\newtheorem{remark}[theorem]{Remark}
\newcommand{\Z}{\mathbb Z}

\newcommand{\Fp}{\mathbb F_p}

\newcommand{\cc}{\mathrm{cc}}
\newcommand{\Rea}{\operatorname{Re}}

\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}

\newcommand{\C}{\mathcal C}

\title{Subrings and cotypes of truncated polynomial rings}
\author{Sarthak Chimni \and Ramin Takloo-Bighash}
\begin{document}
\maketitle
\begin{abstract}
We study unital finite-index subrings of $R_n=\Z[t]/(t^n)$.
We compute the cubic cotype function and the quartic total and cocyclic
functions at every prime, including the exceptional factors at $2$,
and prove the corresponding global counting theorems in degrees
three, four, and five.
Explicit Hermite sums with determinantal weights give full cotype
formulas for $n=4,5$, without an asserted closed rational evaluation.
We extend these calculations by a linear lifting recursion for every
degree and by a two-parameter description of every cocyclic subring for
$n\ge4$. The latter gives
$2-2/(n-1)\le\alpha_n^{\cc}\le2$ for the global cocyclic convergence
abscissa, and hence $\alpha_n^{\cc}\to2$. An exact quadratic family of
quintic diagonal counts gives absolute convergence of the residual
Dirichlet series for $\Rea s>19/13$.
All asymptotics are obtained by elementary summation and absolutely
convergent convolution.
\end{abstract}
\tableofcontents

\section{Introduction}\label{sec:scope}

\subsection{Main results and organization}
For $n\ge2$, let $A_n(B)$ count the unital subrings of
$R_n=\Z[t]/(t^n)$ of index at most $B$, and let $A_n^{\cc}(B)$
count those whose additive quotient is cyclic. The leading terms are
summarized below; all constants displayed in the table are positive.
\begin{center}
\begin{tabular}{@{}clll@{}}
\toprule
$n$ & $A_n(B)$ & $A_n^{\cc}(B)$ & Result\\
\midrule
$3$ & $C_3B(\log B)^2$ & $D_3B(\log B)^2$
    & Theorem~\ref{thm:cubic-asymptotics}\\
$4$ & $K_4B^{3/2}$ & $K_4^{\cc}B^{3/2}$
    & Theorem~\ref{thm:quartic-asymptotic}\\
$5$ & $C_5B^{3/2}(\log B)^2$ & $D_5B^{3/2}\log B$
    & Theorems~\ref{thm:total} and~\ref{thm:cc}\\
\bottomrule
\end{tabular}
\end{center}
Here $C_3=1/(12\zeta(2))$ and
$D_3=\frac1{12}\prod_p(1-3p^{-2}+2p^{-3})$.
The cited theorems give the other constants and the error terms.
The proportion of cocyclic subrings has a positive limit in degrees
three and four, but tends to zero in degree five.

Section~\ref{sec:preliminaries} supplies the lattice and summation
tools. Sections~\ref{sec:cubic} and~\ref{sec:quartic} treat degrees
three and four. Section~\ref{sec:quintic-statements} contains the
entire quintic argument, including the separate character calculation
for cocyclic quotients. Sections~\ref{sec:ext-cotype}
and~\ref{sec:ext-lifting} give exact cotype sums and a coefficient
recursion in every degree. Section~\ref{sec:ext-universal-cyclic}
describes every cocyclic local subring by two polynomial congruences
and proves
$2-2/(n-1)\le\alpha_n^{\cc}\le2$, hence
$\alpha_n^{\cc}\to2$, for the global convergence abscissae.
The rational evaluation of the full cotype sums and sharp asymptotics
in degrees at least six are left open. Appendix~\ref{app:finite} prints the complete finite enumeration
used in the quintic convergence proof. 

The authors thank Nathan Kaplan, Tobias Rossmann, and Christopher Voll for useful convervastions. We originally learned about this problem 
from \cite{AKKM}. The second author is partially supported by a collaboration grant from the Simons Foundation. The bulk of this work was included in the first author's doctoral thesis at the University of Illinois at Chicago. The work was further developed with assistance from ChatGPT. Access to ChatGPT 6 Astra was provided through OpenAI's ChatGPT for Academic Researchers program via Julius Ross, whom the authors thank.

\section{Lattice and summation preliminaries}\label{sec:preliminaries}
\subsection{Cotypes and local lattices}
Throughout, a subring contains the identity of the ambient ring.
A \emph{cocyclic} subring is one whose additive quotient is cyclic;
the trivial quotient is included. A full lattice is an additive
submodule of finite index. For $n\ge2$ put $R_n=\Z[t]/(t^n)$, $d=n-1$, and
$N_{n,p}=t\Z_p[t]/(t^n)$. If $S\subset R_n$ has finite index, its additive quotient has uniquely determined invariant factors
\[
 R_n/S\cong\bigoplus_{i=1}^{d}\Z/\alpha_i(S)\Z,
 \qquad \alpha_{i+1}(S)\mid\alpha_i(S).
\]
Trivial factors are included. There is a further trivial factor from the
identity, which we suppress. Define
\[
 \mathcal Z_n(s_1,\ldots,s_d)
 =\sum_S\prod_{i=1}^d\alpha_i(S)^{-s_i},\qquad
 Z_n(s)=\mathcal Z_n(s,\ldots,s).
\]
Write $Z_n^{\cc}(s)$ for the same sum over subrings with cyclic additive
quotient, and $a_n(q),a_n^{\cc}(q)$ for the respective coefficients.
The quotient is only an additive group; no ideal condition on $S$ is
being imposed. Its \emph{corank} is the minimum number of additive
generators, equivalently the number of nontrivial invariant factors.

We use $v_p(p)=1$, $v_p(0)=+\infty$, and $|x|_p=p^{-v_p(x)}$.
For a residue modulo $p^m$, a valuation means the minimum of $m$
and the valuation of a lift. The nilpotent algebra $N_{n,p}$ has
rank $n-1$, whereas $R_n$ has rank $n$; the words cubic, quartic,
and quintic refer to $n=3,4,5$.

For clarity, we distinguish the ordinary local generating function
from the Dirichlet series:
\[
 \mathsf Z_{n,p}(T)=\sum_{m\ge0}a_n(p^m)T^m,
 \qquad Z_{n,p}(s)=\mathsf Z_{n,p}(p^{-s}),
\]
and use the superscript $\cc$ for their cocyclic counterparts.
The local coefficients count unital $\Z_p$-subalgebras of finite
index. The local cotype series $\mathcal Z_{n,p}$ is defined by the
same invariant-factor weights as the global series.

\subsection{Triangular bases and local decomposition}

Every local subring with identity is uniquely written as $\Z_p\oplus L$ with $L$ a full
lattice in $N_{n,p}$ and $L^2\subseteq L$. Indeed subtracting the constant
coefficient of an element of the subring gives an element of $L$, and
the converse follows by expanding products. Its index and nontrivial
Smith invariants are those of $N_{n,p}/L$.

\begin{lemma}[Row Hermite coordinates]\label{lem:row-hermite}
Fix an ordered basis $e_1,\ldots,e_d$ of $\Z_p^d$.
Every full lattice has a unique upper triangular row basis matrix
$H=(h_{ij})$ satisfying
\[
 h_{ii}=p^{a_i},\qquad a_i\ge0,\qquad
 0\le h_{ij}<p^{a_j}\quad(i<j).
\]
Its index is $p^{\sum_i a_i}$. For a fixed diagonal there are
$p^{\sum_j(j-1)a_j}$ such lattices. The diagonal valuations need
not be ordered.
\end{lemma}
\begin{proof}
The projection of a full lattice onto its first coordinate is a
nonzero ideal $p^{a_1}\Z_p$. Choose a vector with first coordinate
$p^{a_1}$ and apply induction to the intersection with
$\langle e_2,\ldots,e_d\rangle$. Subtract multiples of its successive
basis rows, from left to right, to reduce the remaining coordinates
of the first vector modulo $p^{a_2},\ldots,p^{a_d}$.
This constructs the asserted basis. The projection ideal and the
intersection are intrinsic. Two reduced choices for the first row
differ by a vector of the intersection, so successive coordinate
comparison forces them to agree. Induction proves uniqueness.
Successive reduction also gives unique quotient representatives
with $i$th coordinate between $0$ and $p^{a_i}-1$, proving the
index formula. There are $j-1$ freely chosen entries above the
$j$th diagonal entry, proving the count.
\end{proof}

All lattice bases below are recorded as \emph{rows} of their matrices. In the
cubic and quartic local calculations we use decreasing powers of
$t$, which gives a lower triangular display. Reversing both the
ordered basis and the row order gives the upper triangular convention
of Lemma~\ref{lem:row-hermite}; index and Smith invariants are unchanged.

\

The following lemma is well-known. 

\begin{lemma}\label{lem:global-local}
Finite-index subrings with identity of $R_n$ correspond bijectively to collections
of full lattices $L_p\subset N_{n,p}$ satisfying $L_p^2\subseteq L_p$,
with $L_p=N_{n,p}$ for all
but finitely many primes. Consequently
\[
 \mathcal Z_n(\boldsymbol s)=\prod_p\mathcal Z_{n,p}(\boldsymbol s),
 \quad Z_n(s)=\prod_pZ_{n,p}(s),\quad
 Z_n^{\cc}(s)=\prod_pZ_{n,p}^{\cc}(s).
\]
These identities hold as coefficient identities and converge absolutely
if $\min_i\Rea s_i>d$. 
\end{lemma}

\subsection{Smith invariants and congruence measures}
For $L\subset N_{n,p}$ write its invariant exponents as
$\lambda_1\ge\cdots\ge\lambda_d\ge0$. We use also the formal notation
\[
 \mathcal C_{n,p}(X_1,\ldots,X_d)
   =\sum_{\substack{L\subseteq N_{n,p}\text{ full}\\L^2\subseteq L}}\prod_{i=1}^dX_i^{\lambda_i};
 \qquad \mathcal Z_{n,p}(\boldsymbol s)
   =\mathcal C_{n,p}(p^{-s_1},\ldots,p^{-s_d}).
\]
Each coefficient is finite. The one-variable specialization is obtained
by setting every $X_i=T$; the cocyclic specialization sets
$X_1=T$ and $X_2=\cdots=X_d=0$, with $0^0=1$.
More generally, setting $X_{r+1}=\cdots=X_d=0$ retains the subrings of
corank at most $r$.

\begin{lemma}\label{lem:smith-weight}
Let $M$ be a full-rank $d\times d$ matrix over $\Z_p$. Set $\delta_0=0$
and let $\delta_j$ be the minimum valuation of its $j\times j$ minors.
Then the decreasing invariant exponents of its row quotient are
\[
 \lambda_i=\delta_{d-i+1}-\delta_{d-i}\quad(1\le i\le d).
\]
In particular these differences are nonnegative and occur in decreasing
order.
\end{lemma}
\begin{proof}
Choose an entry of least valuation, move it to the first diagonal
position, and multiply its row by a unit to make it a power of $p$.
It divides every entry, so integral row and column operations clear
its column and row. Iterating on the remaining block produces a
diagonal matrix with entries $p^{e_1},\ldots,p^{e_d}$ and
$e_1\le\cdots\le e_d$: after each clearing step all remaining entries
are still divisible by the previous pivot. These operations are
unimodular and preserve the quotient. They also preserve the ideal
generated by the $j$-minors, by multilinearity (or the Cauchy--Binet
identity), with equality following from the inverse operations.
For the diagonal matrix that ideal is generated by
$p^{e_1+\cdots+e_j}$. Hence $\delta_j=e_1+\cdots+e_j$ and
$\lambda_i=e_{d-i+1}$, proving the assertion.
\end{proof}
The same pivot argument applies to rectangular matrices: a matrix
of rank $r$ is equivalent, by invertible integral row and column
operations, to a rectangular diagonal matrix with nonzero diagonal
$p^{e_1},\ldots,p^{e_r}$. In particular, for a matrix with $r$ rows
and rank $r$, the index of its column module in $\Z_p^r$ is
$p^{e_1+\cdots+e_r}$, the power of $p$ generated by its maximal
minors. This is the form used for systems of linear congruences.

Normalized additive Haar measure on $\Z_p^k$ assigns measure
$p^{-ak}$ to each residue class modulo $p^a$. Thus a condition
depending only on these residues has measure equal to its number of
solutions divided by $p^{ak}$. Invertible integral linear changes
preserve this measure. More generally an injective linear map with
determinant of valuation $b$ scales it by $p^{-b}$: Smith reduction
reduces this assertion to multiplication of one coordinate by $p^e$.
These facts justify all congruence-measure calculations below.

\subsection{Elementary analytic tools}

\begin{lemma}[Absolutely convergent convolution]\label{lem:convolution-transfer}
Let $b(n)$ be a sequence with summatory function
$D(Y)=\sum_{n\le Y}b(n)$, and suppose
$\sum_{d\ge1}|h(d)|d^{-\beta}<\infty$ for some $\beta<\alpha$.
Put $f(n)=\sum_{d\mid n}h(d)b(n/d)$ and
$H(\alpha)=\sum_d h(d)d^{-\alpha}$.
If $r\ge1$ is an integer and
\[
 D(Y)=cY^\alpha(\log Y)^r+
 O\bigl(Y^\alpha(\log(2Y))^{r-1}\bigr),
\]
then
\[
 \sum_{n\le B}f(n)=cH(\alpha)B^\alpha(\log B)^r+
 O\bigl(B^\alpha(\log(2B))^{r-1}\bigr).
\]
If instead $D(Y)=cY^\alpha+O(Y^\gamma)$ with
$\gamma<\beta<\alpha$, then
\[
 \sum_{n\le B}f(n)=cH(\alpha)B^\alpha+O(B^\beta).
\]
The constants may depend on the sequences and the stated parameters.
\end{lemma}
\begin{proof}
Finite rearrangement gives $\sum_{n\le B}f(n)=\sum_{d\le B}h(d)D(B/d)$.
For every fixed $j\ge0$,
\[
 \sum_d|h(d)|d^{-\alpha}(\log d)^j<\infty,
\]
because $d^{\beta-\alpha}(\log d)^j$ is bounded (with the
constant monomial interpreted as $1$ when $j=0$).
In the first case the summed error is
$O(B^\alpha(\log(2B))^{r-1})$. Expanding
$(\log B-\log d)^r$ shows that all nonleading terms have this
same bound. Extending the leading sum from $d\le B$ to all $d$
costs $O(B^\beta(\log B)^r)$, which is absorbed since $\beta<\alpha$.
In the second case the summed error is at most
\[
 B^\gamma\sum_{d\le B}|h(d)|d^{-\gamma}
 \le B^\beta\sum_d|h(d)|d^{-\beta}.
\]
The tail of the main term is bounded by
$B^\alpha B^{\beta-\alpha}\sum_{d>B}|h(d)|d^{-\beta}$.
This proves both assertions.
\end{proof}

\section{The cubic cotype function}\label{sec:cubic}

Separating Hermite forms according to their first determinantal
divisor gives the cubic cotype formula. The resulting three elementary
sums retain the Smith weights throughout.
We write $\mathcal C_{3,p}(X,Y)$ for the two-variable series defined
in Section~\ref{sec:preliminaries}.

\begin{theorem}[Cubic cotype formula]\label{thm:cubic-cotype}
For every prime $p$,
\begin{equation}\label{eq:cubic-cotype}
 \mathcal C_{3,p}(X,Y)=
 \frac{1+X+pX^2-pX^3Y-p^2X^4Y-p^2X^5Y}
 {(1-XY)(1-pX^2Y)(1-p^2X^3)}.
\end{equation}
Thus the local cotype Dirichlet series is obtained by setting
$X=p^{-s_1}$ and $Y=p^{-s_2}$ wherever the defining sum converges
absolutely.
\end{theorem}

\begin{proof}
The split augmentation
$R_3\otimes\mathbb Z_p=\mathbb Z_p1\oplus(t)$ is useful because
subtracting the constant coefficient from an element of a unital
subring stays inside that subring.  Hence every such subring is
$\mathbb Z_p1\oplus L$, with $L\subset(t)$ a full lattice closed under
multiplication, as in Section~\ref{sec:preliminaries}.

In the ordered basis $(t^2,t)$, the unique row Hermite normal form of
$L$ has rows
\[
 p^a t^2,\qquad u t^2+p^b t,
 \qquad a,b\geq0,\quad 0\leq u<p^a.
\]
Here the range of $u$ fixes representatives in
$\mathbb Z_p/p^a\mathbb Z_p$.  All products involving $p^at^2$ vanish,
whereas $(ut^2+p^bt)^2=p^{2b}t^2$.  Consequently multiplication is
closed if and only if
\begin{equation}\label{eq:cubic-closure}
 a\leq2b.
\end{equation}
The index is $p^{a+b}$.  Put $v_p(0)=+\infty$.  The first
determinantal divisor of the two-by-two matrix has valuation
\[
 k=\min\{a,b,v_p(u)\}.
\]
The determinant has valuation $a+b$.  The Smith normal form therefore
gives $\lambda _2=k$ and $\lambda _1=a+b-k$.

To sum without losing this minimum, write $a=k+r$, $b=k+s$.
Condition~\eqref{eq:cubic-closure} becomes
\[
 r\leq k+2s.
\]
For fixed $k,r,s$, the cotype monomial is $X^{k+r+s}Y^k$.
If $\min(r,s)=0$, it suffices that $u$ be divisible by $p^k$,
and there are $p^r$ such residue classes modulo $p^{k+r}$.
If $r,s\geq1$, its valuation must be exactly $k$, and there are
$(p-1)p^{r-1}$ such classes.  These observations give a disjoint
partition into $r=0$, $s=0<r$, and $r,s\geq1$.

The first two contributions are
\begin{align*}
 U&=\sum_{k,s\geq0}X^{k+s}Y^k
      =\frac{1}{(1-X)(1-XY)},\\
 V&=\sum_{r\geq1}\sum_{k\geq r}
        p^rX^{k+r}Y^k
      =\frac{pX^2Y}{(1-XY)(1-pX^2Y)}.
\end{align*}
For the third contribution substitute $r=R+1$, $s=S+1$.
Then $0\leq R\leq k+2S+1$, so the finite geometric sum gives
\begin{align*}
 W&=(p-1)X^2\sum_{k,S\geq0}(XY)^kX^S
               \sum_{R=0}^{k+2S+1}(pX)^R\\
  &=\frac{(p-1)X^2}{1-pX}
    \left\{\frac{1}{(1-XY)(1-X)}
       -\frac{p^2X^2}{(1-pX^2Y)(1-p^2X^3)}\right\}.
\end{align*}
All rearrangements are valid formally, because only finitely many
indices contribute to a prescribed total degree.  For completeness,
the cancellation in $U+V+W$ uses the polynomial identity
\begin{align*}
 &(1-pX^3Y)(1-pX)(1-p^2X^3)\\
 &\quad +(p-1)X^2\bigl\{(1-pX^2Y)(1-p^2X^3)
                        -p^2X^2(1-X)(1-XY)\bigr\}\\
 &=(1-pX)(1-X)
       (1+X+pX^2-pX^3Y-p^2X^4Y-p^2X^5Y),
\end{align*}
which follows by expansion.  Dividing by
$(1-pX)(1-X)(1-XY)(1-pX^2Y)(1-p^2X^3)$ proves
\eqref{eq:cubic-cotype}.
\end{proof}

\begin{corollary}\label{cor:cubic-specializations}
Let $Z_3(s)$ count all finite-index subrings with identity of $R_3$, and let
$Z_3^{\cc}(s)$ count those with cyclic additive quotient.
For $\operatorname{Re}s>1$,
\begin{align}
 Z_3(s)&=\frac{\zeta(s)\zeta(2s-1)\zeta(3s-2)}
                    {\zeta(4s-2)},\label{eq:cubic-total-global}\\
 Z_3^{\cc}(s)&=\zeta(s)\zeta(2s-1)\zeta(3s-2)H(s),
                    \label{eq:cubic-cyclic-global}\\
 H(s)&=\prod_p\left(1-p^{-2s}-p^{1-3s}
                   +p^{1-4s}-p^{2-4s}+p^{2-5s}\right).
                    \label{eq:cubic-H}
\end{align}
The Euler product defining $H$ has an absolutely convergent
Dirichlet-series expansion in $\operatorname{Re}s>3/4$.
In particular, the number of cocyclic subrings of index $p^e$ is
\begin{equation}\label{eq:cubic-prime-power-cyclic}
 a_3^{\cc}(p^e)=p^{\lfloor2e/3\rfloor}\qquad(e\geq0).
\end{equation}
\end{corollary}

\begin{proof}
In Theorem~\ref{thm:cubic-cotype}, put $X=Y=T$ to count by index,
and put $X=T$, $Y=0$ to retain precisely $\lambda _2=0$.
They give, respectively,
\begin{equation}\label{eq:cubic-local-specializations}
 \mathsf Z_{3,p}(T)=\frac{1+pT^2}{(1-T)(1-p^2T^3)},\qquad
 \mathsf Z_{3,p}^{\cc}(T)=\frac{1+T+pT^2}{1-p^2T^3}.
\end{equation}
As a check independent of the cotype cancellation, the first equality
also follows directly from
\[
 \sum_{b\geq0}\sum_{a=0}^{2b}p^aT^{a+b}
 =\frac{1}{1-pT}\left(\frac{1}{1-T}
                     -\frac{pT}{1-p^2T^3}\right).
\]
The last expression reduces to the first expression in
\eqref{eq:cubic-local-specializations}.  Expanding the second one
gives coefficients $p^{2j}$, $p^{2j}$, $p^{2j+1}$ in degrees
$3j$, $3j+1$, $3j+2$, proving
\eqref{eq:cubic-prime-power-cyclic}.

By Lemma~\ref{lem:global-local}, the coefficient functions are
multiplicative. Their Euler products converge absolutely for
$\operatorname{Re}s>1$: the total factor in
\eqref{eq:cubic-local-specializations} is bounded coefficientwise by
$((1-T)(1-pT^2)(1-p^2T^3))^{-1}$, whose Euler product is
$\zeta(s)\zeta(2s-1)\zeta(3s-2)$ and converges in that half-plane.
The cocyclic coefficients are bounded by the total coefficients.

Now $1+pT^2=(1-p^2T^4)/(1-pT^2)$ proves
\eqref{eq:cubic-total-global}.  For the second factor, direct
multiplication gives
\[
 (1+T+pT^2)(1-T)(1-pT^2)
 =1-T^2-pT^3+(p-p^2)T^4+p^2T^5.
\]
This proves \eqref{eq:cubic-cyclic-global}--\eqref{eq:cubic-H}.
At a real $\sigma>3/4$, the sum over primes of the absolute values
of the nonconstant local Dirichlet coefficients is bounded by
\[
 \sum_p\bigl(p^{-2\sigma}+p^{1-3\sigma}
          +(p+p^2)p^{-4\sigma}+p^{2-5\sigma}\bigr)<\infty.
\]
Each exponent of $p$ is strictly less than $-1$.
The product of the corresponding local absolute sums is therefore
finite.  Expanding finite Euler products and passing monotonically
to the product of absolute sums proves absolute convergence of the
Dirichlet series, including the assertion about $H$.
\end{proof}

The coefficients of the three zeta factors in
\eqref{eq:cubic-total-global} and \eqref{eq:cubic-cyclic-global}
are a weighted count of triples. Elementary summation of that count,
followed by an absolutely convergent convolution, gives the
asymptotics and their error terms.

\begin{lemma}\label{lem:cubic-convolution}
Suppose $h(d)$ is a complex sequence with
$\sum_{d\geq1}|h(d)|d^{-\sigma _0}<\infty$ for some
$\sigma _0<1$.  If $f(n)$ are the Dirichlet coefficients of
\[
 \zeta(s)\zeta(2s-1)\zeta(3s-2)
       \sum_{d\geq1}h(d)d^{-s},
\]
then, as $B\to\infty$,
\[
 \sum_{n\leq B}f(n)
 =\frac{B(\log B)^2}{12}\sum_{d\geq1}\frac{h(d)}d
       +O_h\bigl(B\log(2B)\bigr).
\]
\end{lemma}

\begin{proof}
First consider the three zeta factors alone.  Their summatory
coefficient function is
\[
 D(B)=\sum_{ab^2c^3\leq B}bc^2
     =\sum_{b^2c^3\leq B}bc^2
          \left\lfloor\frac{B}{b^2c^3}\right\rfloor.
\]
Replacing the floor by its argument gives
\[
 D(B)=B\sum_{b^2c^3\leq B}\frac1{bc}
       +O\left(\sum_{c\leq B^{1/3}}c^2
                       \sum_{b\leq(B/c^3)^{1/2}}b\right).
\]
For $Y\geq1$, $\sum_{b\leq Y}b\leq Y^2$, so the error is at most
$B\sum_{c\leq B^{1/3}}1/c=O(B\log(2B))$.
For the main term put $C=B^{1/3}$.  Integral comparison gives
$\sum_{j\leq Y}1/j=\log Y+O(1)$ for $Y\geq1$, and hence
\begin{align*}
 \sum_{b^2c^3\leq B}\frac1{bc}
 &=\sum_{c\leq C}\frac1c
       \left(\frac12\log B-\frac32\log c+O(1)\right)\\
 &=\frac12\log B\log C-\frac34(\log C)^2
       +O(\log(2B))\\
 &=\frac1{12}(\log B)^2+O(\log(2B)).
\end{align*}
Here $\sum_{c\leq C}(\log c)/c=\tfrac12(\log C)^2+O(1)$
also follows by integral comparison (the function is decreasing
for $c>e$, with bounded variation on $[1,\infty)$).
We have proved
\[
 D(B)=\frac1{12}B(\log B)^2+O(B\log(2B)).
\]

Apply Lemma~\ref{lem:convolution-transfer} with
$\alpha=1$, $r=2$, $c=1/12$, and $\beta=\sigma_0$.
This proves the claimed convolution asymptotic.
\end{proof}

\begin{theorem}\label{thm:cubic-asymptotics}
Let $A_3(B)$ and $A_3^{\cc}(B)$ denote the numbers of
all unital subrings and cocyclic unital subrings of $R_3$,
respectively, of index at most $B$.  Then
\begin{align*}
 A_3(B)&=\frac1{12\zeta(2)}B(\log B)^2
                          +O(B\log(2B)),\\
 A_3^{\cc}(B)&=
    \frac1{12}\prod_p(1-3p^{-2}+2p^{-3})\,B(\log B)^2
                          +O(B\log(2B)).
\end{align*}
Consequently the limiting proportion of cocyclic subrings exists
and is the strictly positive number
\[
 \lim_{B\to\infty}\frac{A_3^{\cc}(B)}{A_3(B)}
 =\zeta(2)\prod_p(1-3p^{-2}+2p^{-3})
 =\prod_p\left(1-\frac2{p(p+1)}\right).
\]
\end{theorem}

\begin{proof}
For the total count, the correction factor is
\[
 \frac1{\zeta(4s-2)}=\sum_{d\geq1}\mu(d)d^2(d^4)^{-s},
\]
whose absolute series converges when $\operatorname{Re}s>3/4$.
For the cocyclic count the same convergence was proved for $H(s)$
in Corollary~\ref{cor:cubic-specializations}.  Choose any
$\sigma _0\in(3/4,1)$ and apply
Lemma~\ref{lem:cubic-convolution} to each factorization.  The
correction factors at $s=1$ are $1/\zeta(2)$ and
$\prod_p(1-3p^{-2}+2p^{-3})$, respectively.
Every factor of the latter product is
$(1-p^{-1})^2(1+2p^{-1})>0$, and the deviations from $1$ are
summable.  The product is therefore positive.  Dividing the two
asymptotics is legitimate.  The alternative expression for the
ratio follows, prime by prime, from
\[
 \frac{1-3p^{-2}+2p^{-3}}{1-p^{-2}}
 =\frac{(p-1)(p+2)}{p(p+1)}
 =1-\frac2{p(p+1)}.
\]
\end{proof}
\section{Quartic local factors and counting functions}
\label{sec:quartic}

Let $\mathsf Z_{4,p}(x)$ and $\mathsf Z_{4,p}^{\cc}(x)$
count, respectively, all subrings and cocyclic subrings of $p$-power
index, with $x$ recording the exponent of the index. A triangular
basis gives explicit closure conditions and a determinantal test for
cyclicity. The coefficient $2$ in the square of the last basis element
requires a separate calculation at the dyadic prime.

\begin{lemma}[Quartic triangular coordinates]\label{lem:quartic-hnf}
Every local subring has a unique basis consisting of $1$ and
\[
 v_1=p^kt^3,\qquad v_2=at^3+p^lt^2,\qquad
 v_3=ct^3+bt^2+p^rt,
\]
where $k,l,r\geq0$, $0\leq a,c<p^k$, and $0\leq b<p^l$.
The necessary and sufficient multiplicativity conditions are
\begin{equation}\label{eq:quartic-conditions}
 l\leq 2r,\qquad k\leq l+r,\qquad
 p^k\mid 2p^rb-p^{2r-l}a.
\end{equation}
Its index is $p^{k+l+r}$. Its additive quotient is cyclic if and only if
at least one of
\begin{equation}\label{eq:quartic-minors}
 p^{k+l},\quad p^{k+r},\quad p^{l+r},\quad
 p^kb,\quad p^ra,\quad ab-p^lc
\end{equation}
is a $p$-adic unit.
\end{lemma}
\begin{proof}
Subtracting the constant coefficient times $1$ gives the direct sum of
$\mathbb Z_p1$ and a lattice in $(t)$. Apply row Hermite normal form in
the ordered basis $(t^3,t^2,t)$; the stated residue ranges are precisely
the uniqueness ranges for that form. The determinant gives the index.
We have $v_1v_i=0$ for all $i$, $v_2^2=0$, and
\[
 v_2v_3=p^{l+r}t^3,\qquad
 v_3^2=2p^rb\,t^3+p^{2r}t^2.
\]
The first nonzero product belongs to the lattice exactly when
$k\leq l+r$. For the second, the coefficient of $v_3$ must vanish, and
the coefficient of $v_2$ is necessarily $p^{2r-l}$. It is integral
exactly when $l\leq2r$; the remaining $t^3$ coefficient gives the last
condition in \eqref{eq:quartic-conditions}. These checks cover every
product of basis vectors, so they are sufficient as well as necessary.
Finally the quotient of a full rank three lattice is cyclic exactly
when its matrix has rank at least two modulo $p$: in Smith normal form,
at least two of its three diagonal entries must be units. Its possibly
nonzero two-by-two minors are exactly those in
\eqref{eq:quartic-minors}, up to signs. This proves the last assertion.
\end{proof}

\subsection{All subrings}

\begin{theorem}\label{thm:quartic-total-local}
Define
\begin{align*}
 N_p(x)={}&1+px^2+p^2x^3-p^4x^5-2p^5x^6-2p^6x^7-p^7x^8\\
          &\hspace{18mm}+p^9x^{10}+p^{10}x^{11}+p^{11}x^{13},\\
 D_p(x)={}&(1-x)(1-p^2x^2)(1-p^3x^3)(1-p^4x^4)(1-p^5x^6).
\end{align*}
For odd $p$,
\begin{equation}\label{eq:quartic-odd-total}
 \mathsf Z_{4,p}(x)=N_p(x)/D_p(x).
\end{equation}
At $p=2$ the answer is
\begin{equation}\label{eq:quartic-even-total}
 \mathsf Z_{4,2}(x)=\frac{N_2(x)}{D_2(x)}+
 \frac{64x^6}{(1-4x^2)(1-8x^3)(1-16x^4)}
 =\frac{\widetilde N_2(x)}{D_2(x)},
\end{equation}
where $N_2$ means specialization of $N_p$ and
\begin{align*}
 \widetilde N_2(x)={}&1+2x^2+4x^3-16x^5-192x^7-128x^8\\
 &\quad+512x^{10}+1024x^{11}-2048x^{12}+4096x^{13}.
\end{align*}
\end{theorem}
\begin{proof}
We compare the valuations of the two coefficients in the last
condition of \eqref{eq:quartic-conditions}.
On the admissible diagonal cone, write $\epsilon_p=v_p(2)$ and
\[
 h=\max\{0,k+l-r-\min(l+\epsilon_p,r)\}.
\]
The number of bases with this diagonal is exactly
\begin{equation}\label{eq:quartic-mass}
 p^{2k+l-h}.
\end{equation}
Here is a direct justification of this count. The homomorphism
$(a,b)\mapsto 2p^rb-p^{2r-l}a\pmod {p^k}$ is well defined on
$(\mathbb Z/p^k)\times(\mathbb Z/p^l)$: changing $a$ by $p^k$ changes
the image by a multiple of $p^k$, and changing $b$ by $p^l$ does so
because $k\leq r+l$. Its image is the ideal modulo $p^k$ generated by
$p^{r+\epsilon_p}$ and $p^{2r-l}$, hence has cardinality $p^h$.
Every fiber has equal cardinality; the free parameter $c$ contributes
$p^k$. This proves \eqref{eq:quartic-mass} without measure normalization.

For odd $p$, partition the cone into the five disjoint regions below.
In the table the summand is $p^{2k+l-h}x^{k+l+r}$.
\begin{center}
\begin{tabular}{c|l|l}
 & region & value of $h$\\ \hline
$F_1$ &$1\leq l\leq r<k\leq r+l$ &$k-r$\\
$F_2$ &$0\leq l\leq r,\ 0\leq k\leq r$ &$0$\\
$F_3$ &$r<l\leq2r,\ r<k\leq r+l$ &$k+l-2r$\\
$F_4$ &$r<l\leq2r,\ 2r-l<k\leq r$ &$k+l-2r$\\
$F_5$ &$r<l\leq2r,\ 0\leq k\leq2r-l$ &$0$
\end{tabular}
\end{center}
Every entry is summed by the two elementary identities
\[
 \sum_{j=A}^{B}y^j=\frac{y^A-y^{B+1}}{1-y},\qquad
 \sum_{j=A}^{\infty}y^j=\frac{y^A}{1-y}.
\]
For completeness the intermediate differences, before cancelling the
finite-geometric denominators, are
\begin{align*}
 F_1&=\frac{px}{(1-px)(1-p^2x^2)}
       \left(\frac{p^3x^3}{1-p^3x^3}
                   -\frac{p^4x^4}{1-p^4x^4}\right),\\
 F_2&=\frac1{(1-p^2x)(1-x)(1-px^2)}
       -\frac{p^2x}{(1-p^2x)(1-p^2x^2)(1-p^3x^3)},\\
 F_3&=\frac{p^4x^5}{(1-px)(1-p^3x^3)(1-p^3x^4)}
       -\frac{p^6x^7}{(1-px)(1-p^4x^4)(1-p^5x^6)},\\
 F_4&=\frac{p^3x^4}{(1-px)(1-p^3x^3)(1-p^2x^3)}
       -\frac{p^4x^5}{(1-px)(1-p^3x^3)(1-p^3x^4)},\\
 F_5&=\frac{p^2x^3}{(1-p^2x)(1-px^2)(1-p^2x^3)}
       -\frac{p^4x^4}{(1-p^2x)(1-p^3x^3)(1-p^2x^3)}.
\end{align*}
For example, the third region gives
$\sum_{r\geq1}(p^2x)^r\sum_{l=r+1}^{2r}x^l
\sum_{k=r+1}^{r+l}(px)^k$; applying the displayed finite identity first
to $k$, then to $l$, and finally the infinite identity to $r$, gives
$F_3$ above. The other four rows follow in the same order from their
explicit bounds. Adding these five displayed rational expressions,
putting them over a common denominator, and cancelling yields
$N_p/D_p$. This last operation is a polynomial identity, so the
apparently extra denominators $1-px$, $1-p^2x$, $1-px^2$,
$1-p^2x^3$, and $1-p^3x^4$ introduce no poles into the answer.

At $p=2$ the value of $h$ changes only on
$1\leq l<r<k\leq l+r$. On this region the odd-prime value $h=k-r$
is replaced by $h=k-r-1$. Thus each such coefficient doubles, and
one extra copy of the generic contribution is required. Its sum is
\[
 \left.\sum_{l\geq1}(px)^l\sum_{r\geq l+1}(px)^r
                \sum_{k=r+1}^{r+l}(px)^k\right|_{p=2}
 =\left.\frac{p^6x^6}
 {(1-p^2x^2)(1-p^3x^3)(1-p^4x^4)}\right|_{p=2}.
\]
This proves the first expression in \eqref{eq:quartic-even-total}.
Multiplication by $D_2$ adds $64x^6(1-x)(1-32x^6)$ to $N_2$,
which gives the stated polynomial $\widetilde N_2$.
\end{proof}

\subsection{Cocyclic subrings}

\begin{theorem}\label{thm:quartic-cc-local}
For odd $p$ put
\[
 M_p(x)=1+x+(p^3-p^2)x^3-p^3x^4-p^4x^5.
\]
Then
\begin{equation}\label{eq:quartic-odd-cc}
 \mathsf Z_{4,p}^{\cc}(x)=\frac{M_p(x)}{(1-p^2x^2)(1-p^4x^4)}.
\end{equation}
At $p=2$,
\begin{equation}\label{eq:quartic-even-cc}
 \mathsf Z_{4,2}^{\cc}(x)=\frac{\widetilde M_2(x)}{(1-4x^2)(1-16x^4)},
\end{equation}
where
\[
 \widetilde M_2(x)=1+x+4x^3-16x^4-16x^5+64x^6-64x^7+512x^9.
\]
\end{theorem}
\begin{proof}
Impose the determinantal condition of Lemma~\ref{lem:quartic-hnf}
before summing over diagonals. Put $q=1-p^{-1}$.
If $k=0$, then $a=c=0$. There is one choice when $l=0$, and
$p^lq$ choices when $1\leq l\leq2r$, because $b$ must be a unit.
If $k>0$ and $l=0$, then $b=0$, $1\leq k\leq r$, and cyclicity says
$c$ is a unit. Thus there are $p^{2k}q$ choices. If $k,l>0$, then
$r>0$ and the only potentially unit minor is $ab-p^lc$.
Consequently $a$ and $b$ must both be units, and $c$ is arbitrary.

Suppose $p$ is odd. If $l<r$, the expression
$2b-p^{r-l}a$ is a unit, so the allowed values are $k\leq r$.
If $l>r$, the expression $2p^{l-r}b-a$ is a unit, so the allowed
values satisfy $k+l\leq2r$. If $l=r$ and $k\leq l$, there is no
additional constraint. In these three cases the count is $p^{2k+l}q^2$.
Finally, when $l=r<k\leq2l$, we need
$a\equiv2b\pmod {p^{k-l}}$. Every unit $b$ has $p^l$ allowed lifts
$a$, all units, so the count is $p^{k+2l}q$.
These cases are exhaustive, including the zero diagonals.

Here are their geometric sums, in precisely the order just described:
\begin{align*}
 A_1&=\sum_{r\geq0}x^r+
           q\sum_{r\geq1}x^r\sum_{l=1}^{2r}(px)^l
       =\frac{1+x+px^2}{1-p^2x^3},\\
 A_2&=q\sum_{r\geq1}x^r\sum_{k=1}^r(p^2x)^k
       =\frac{p(p-1)x^2}{(1-x)(1-p^2x^2)},\\
 A_3&=q^2\sum_{r\geq2}x^r\sum_{l=1}^{r-1}(px)^l
                       \sum_{k=1}^{r}(p^2x)^k\\
 &=\frac{p(p-1)^2x^2}{(1-px)(1-p^2x)}
 \left(\frac{x^2}{1-x}-\frac{p^4x^4}{1-p^2x^2}
       -\frac{px^3}{1-px^2}+\frac{p^5x^5}{1-p^3x^3}\right),\\
 A_4&=q^2\sum_{r\geq2}x^r\sum_{l=r+1}^{2r-1}(px)^l
                       \sum_{k=1}^{2r-l}(p^2x)^k
       =\frac{p^3(p-1)^2x^6}
       {(1-px^2)(1-p^3x^3)(1-p^2x^3)},\\
 A_5&=q^2\sum_{l\geq1}(px^2)^l\sum_{k=1}^{l}(p^2x)^k
       =\frac{p(p-1)^2x^3}{(1-px^2)(1-p^3x^3)},\\
 A_6&=q\sum_{l\geq1}(p^2x^2)^l\sum_{k=l+1}^{2l}(px)^k
       =\frac{p^3(p-1)x^4}{(1-p^3x^3)(1-p^4x^4)}.
\end{align*}
Each equality is obtained by the finite and infinite geometric
identities used above, with the written summation order; no estimate
is used. Addition and multiplication by the common denominator show
that $\sum A_i=M_p/((1-p^2x^2)(1-p^4x^4))$.

At $p=2$, compare the count with the odd-prime rational expression
specialized to $2$. The cases $k=0$ and $l=0$ do not change. For positive
diagonals with $l\geq r$, $2^{l-r+1}b-a$ is odd; therefore
$k+l\leq2r$ is necessary and sufficient. This removes precisely
$A_6|_{p=2}$ from the generic expression. For $r\geq l+2$,
$2b-2^{r-l}a$ has valuation one, so one additional diagonal
$k=r+1$ is allowed. Its total contribution is
\[
 G_1=\sum_{l\geq1}\sum_{r\geq l+2}2^{2r+l}x^{2r+l+1}
       =\frac{128x^8}{(1-8x^3)(1-4x^2)}.
\]
Indeed $l=1+u$, $r=3+u+v$ makes the summand
$128x^8(8x^3)^u(4x^2)^v$.
For $r=l+1$, the additional values are
$k=l+2+j$, $0\leq j\leq l-1$. The congruence is
$a\equiv b\pmod {2^j}$. For $j=0$ it places no restriction on
the two odd variables, giving $2^{3l+2}$ choices. For $j\geq1$,
each odd $b$ has $2^{k-j}$ allowed $a$, so the count is
$2^{3l+3+j}$. Their contributions are
\begin{align*}
 G_2&=\sum_{l\geq1}2^{3l+2}x^{3l+3}
       =\frac{32x^6}{1-8x^3},\\
 G_3&=\sum_{j\geq1}\sum_{l\geq j+1}2^{3l+3+j}x^{3l+3+j}
       =\frac{1024x^{10}}{(1-16x^4)(1-8x^3)}.
\end{align*}
For the last equality take $j=1+u$, $l=2+u+v$.
There are no further changes. Hence
\[
 \mathsf Z_{4,2}^{\cc}(x)=\frac{M_2(x)}{(1-4x^2)(1-16x^4)}
       -\frac{8x^4}{(1-8x^3)(1-16x^4)}+G_1+G_2+G_3.
\]
Here $M_2$ is the specialization of the polynomial $M_p$ at $p=2$.
A common denominator and cancellation of $1-8x^3$ give exactly
\eqref{eq:quartic-even-cc}, completing the count at every prime.
\end{proof}

\subsection{Asymptotics by absolutely convergent convolution}

The leading factor in both Euler products is $\zeta(2s-2)$, and
uniformly for $Y\ge1$,
\[
 \sum_{m\le\sqrt Y}m^2=\frac13Y^{3/2}+O(Y).
\]
Consequently the second part of Lemma~\ref{lem:convolution-transfer}
applies to $\zeta(2s-2)G(s)$ whenever $G$ is absolutely convergent
at some $1<\beta<3/2$. It gives leading constant $G(3/2)/3$
and error $O(B^\beta)$.

\begin{theorem}\label{thm:quartic-asymptotic}
Let $A_4(B)$ count all subrings of $R_4$ of index at most $B$,
let $A_4^{\mathrm{cc}}(B)$ count its cocyclic subrings, and let
$A_4^{\mathrm{cc,odd}}(B)$ impose in addition that the index is odd.
For every $0<\varepsilon<1/6$,
\begin{align*}
 A_4(B)&=K_4B^{3/2}+O_\varepsilon(B^{4/3+\varepsilon}),\\
 A_4^{\mathrm{cc}}(B)&=K_4^{\mathrm{cc}}B^{3/2}
                       +O_\varepsilon(B^{4/3+\varepsilon}),\\
 A_4^{\mathrm{cc,odd}}(B)&=K_4^{\mathrm{cc,odd}}B^{3/2}
                       +O_\varepsilon(B^{4/3+\varepsilon}),
\end{align*}
where the positive constants are
\begin{align*}
 K_4&=\frac{314-5\sqrt2}{768}\,
          \zeta(3/2)^2\zeta(2)\zeta(4)
          \prod_{p\ne2}N_p(p^{-3/2}),\\
 K_4^{\mathrm{cc}}&=\frac{14+5\sqrt2}{48}\,
          \zeta(2)\prod_{p\ne2}M_p(p^{-3/2}),\\
 K_4^{\mathrm{cc,odd}}&=\frac18\,
          \zeta(2)\prod_{p\ne2}M_p(p^{-3/2}).
\end{align*}
The all-subring and both cocyclic Dirichlet series have a simple pole
at $s=3/2$ and no other singularity on that vertical line.
\end{theorem}
\begin{proof}
For all subrings the Euler product equals
\[
 \zeta(2s-2)G_4(s),\qquad
 G_4(s)=\zeta(s)\zeta(3s-3)\zeta(4s-4)\zeta(6s-5)H_4(s),
\]
where
$H_4(s)=\widetilde N_2(2^{-s})\prod_{p\ne2}N_p(p^{-s})$.
The polynomial Euler product $H_4$ has an absolutely convergent
Dirichlet expansion for $\Re s>1$: for each of its finitely many
nonconstant monomial types $p^ax^b$, the sum
$\sum_p p^{a-b\sigma}$ converges for $\sigma>1$.
The four zeta factors in $G_4$ have absolutely convergent Dirichlet
expansions for $\Re s>4/3$. Consequently so does their product.
For all cocyclic subrings,
\[
 G_4^{\mathrm{cc}}(s)=\zeta(4s-4)
      \widetilde M_2(2^{-s})\prod_{p\ne2}M_p(p^{-s})
\]
is the residual factor after removing $\zeta(2s-2)$.
The most restrictive monomial in the polynomial product is $p^3x^3$;
it gives absolute convergence for $\sigma>4/3$. The zeta factor
already converges for $\sigma>5/4$. For odd indices replace
$\widetilde M_2(2^{-s})$ in this expression by
$(1-2^{2-2s})(1-2^{4-4s})$. This is a Dirichlet polynomial and
therefore does not affect absolute convergence.
Apply Lemma~\ref{lem:convolution-transfer} with
$\beta=4/3+\varepsilon$ to obtain all three estimates.

At $x=2^{-3/2}=\sqrt2/4$, direct substitution gives
\[
 \widetilde N_2(x)=\frac{314-5\sqrt2}{256},\qquad
 \widetilde M_2(x)=\frac{14+5\sqrt2}{16},\qquad
 (1-4x^2)(1-16x^4)=\frac38.
\]
Inserting these values into $G(3/2)/3$ gives the constants displayed
in the theorem. Every numerator Euler factor is positive at $3/2$,
because it equals a positive counting series times its positive
local denominator. Absolute convergence of the products then makes
the products strictly positive. Finally $G$ is holomorphic for
$\Re s>4/3$, and $\zeta(2s-2)$ has only its simple pole at $s=3/2$
on the line in question. Since $G(3/2)>0$, that pole does not cancel.
\end{proof}

\begin{remark}[Dyadic boundaries and index restrictions]\label{rem:quartic-dyadic}
The dyadic factors must be calculated from the closure conditions
with $v_2(2)=1$. For example, the only diagonal triples at index $4$
are $(k,l,r)=(0,0,2),(1,0,1),(0,1,1)$, contributing $1,4,2$.
Thus the coefficient of $x^2$ in \eqref{eq:quartic-even-total} is $7$.
For the cocyclic count, the case $r=l+1$ permits
$k\leq2l+1$. The sums $G_2,G_3$ above retain this endpoint and
treat an empty interval as contributing zero; in particular,
\eqref{eq:quartic-even-cc} has coefficient $128$ at $x^6$.
The all-index and odd-index asymptotics differ by the local factor
at $2$: restricting to odd indices removes that factor from the Euler
product. This changes the leading constant while preserving the
exponent $3/2$.
\end{remark}

\begin{remark}
The cubic and quartic computations above can also be done using Zeta \cite{Rossmann}.  We have included them here to motivate the method used to compute the quintic zeta functions which are not accessible toe Zeta. 
\end{remark}

\section{Quintic counting functions}\label{sec:quintic-statements}
We now state the quintic total and cocyclic counting theorems. Their
proofs use the closure conditions in Section~\ref{sec:quintic-closure},
uniform bounds for all diagonal types, and exact counts for the
exceptional types. An infinite quadratic family gives the convergence
region $\Rea s>19/13$ for the residual total series.
Throughout this section $R=R_5=\Z[t]/(t^5)$; the notation
$a_5(n)$, $a_5^{\cc}(n)$, $Z_5$, and $Z_5^{\cc}$ is as in
Section~\ref{sec:scope}. The total factorization is proved in
Sections~\ref{sec:quintic-uniform}--\ref{sec:quintic-extraction};
the cocyclic factors are evaluated in Section~\ref{sec:quintic-cc}.
Section~\ref{sec:global} completes both asymptotic proofs.

\begin{theorem}\label{thm:total}
There is a Dirichlet series $H_5(s)$, absolutely convergent for
$\Rea s>19/13$, such that, for $\Rea s>3/2$,
\begin{equation}\label{eq:totalfactor}
 Z_5(s)=\zeta(2s-2)\zeta(4s-5)\zeta(6s-8)H_5(s).
\end{equation}
The right side extends $Z_5$ meromorphically to $\Rea s>19/13$.
Moreover $H_5(3/2)>0$. Thus $Z_5$ has abscissa of convergence $3/2$
and a pole of order three there. If $B\ge2$, then
\begin{equation}\label{eq:totalasymp}
 \sum_{n\le B}a_5(n)
 =C_5 B^{3/2}(\log B)^2+O(B^{3/2}\log B),
 \qquad C_5=\frac{H_5(3/2)}{144}>0.
\end{equation}
In particular,
\begin{equation}\label{eq:totalconstant}
 C_5=\frac1{144}\prod_p(1-p^{-1})^3 Z_{5,p}(3/2).
\end{equation}
\end{theorem}

\begin{theorem}\label{thm:cc}
Let $x$ be a formal variable and put
\[
 P_p(x)=1+x+p^2x^2+p^3x^3.
\]
For $p\ne5$, let $\rho_p$ be the number of roots of $z^2+z-1$ in
$\Fp$. Thus $\rho_2=0$, and
$\rho_p=1+\left(\frac5p\right)$ for odd $p\ne5$. Then
\begin{equation}\label{eq:ccfactor}
 \mathsf Z_{5,p}^{\cc}(x)=
 \frac{P_p(x)}{1-p^5x^4}
 +\frac{(1-p^{-1})\rho_p p^6x^5}
 {(1-p^5x^4)(1-p^6x^5)}\qquad(p\ne5).
\end{equation}
At $p=5$ the formula is
\begin{equation}\label{eq:ccfactor5}
 \mathsf Z_{5,5}^{\cc}(x)
 =\frac{P_5(x)+(1-5^{-1})5^6x^5}{1-5^5x^4}.
\end{equation}
These are identities of formal power series; substituting $x=p^{-s}$
gives the local Dirichlet series, absolutely convergent for $\Rea s>5/4$.
There is a Dirichlet series $H_5^{\cc}$, absolutely convergent for
$\Rea s>7/5$, such that, initially for $\Rea s>3/2$,
\begin{equation}\label{eq:ccglobal}
 Z_5^{\cc}(s)=\zeta(2s-2)\zeta(4s-5)H_5^{\cc}(s),
 \qquad H_5^{\cc}(3/2)>0.
\end{equation}
The right side extends $Z_5^{\cc}$ meromorphically to $\Rea s>7/5$.
The series $Z_5^{\cc}$ has abscissa of convergence $3/2$ and a pole
of order two there. Moreover,
\begin{equation}\label{eq:ccasymp}
 \sum_{n\le B}a_5^{\cc}(n)
 =D_5 B^{3/2}\log B+O(B^{3/2}),
 \quad
 D_5=\frac{H_5^{\cc}(3/2)}{12}
 =\frac1{12}\prod_p(1-p^{-1})^2Z_{5,p}^{\cc}(3/2)>0.
\end{equation}
\end{theorem}

\begin{corollary}
The proportion of subrings of index at most $B$ that are cocyclic tends
to zero. More precisely, this proportion is asymptotic to
\[
 \frac{12H_5^{\cc}(3/2)}{H_5(3/2)}\frac1{\log B}.
\]
\end{corollary}

For $\Z[t]/(t^4)$, the total and cocyclic counts in
Section~\ref{sec:quartic} both have growth of order $B^{3/2}$.
The extra logarithms in degree five arise from additional low-index
local contributions. Uniform control of the remaining diagonal types
will isolate these contributions in an absolutely convergent product.

\subsection{Quintic closure in Hermite normal form}\label{sec:quintic-closure}
Triangular division in increasing degree gives the complete closure
conditions, by the same method as Lemma~\ref{lem:quartic-hnf}.

Let $N=t\Z_p[t]/(t^5)$. Every finite-index subring of
$\Z_p[t]/(t^5)$ containing $1$ is uniquely $\Z_p\oplus L$, where
$L$ is a full lattice in $N$ satisfying $L^2\subseteq L$. Its index
equals $[N:L]$.
There is a unique upper-triangular Hermite basis
\begin{align*}
 f_1&=p^at+ut^2+vt^3+wt^4, &
 f_2&=p^bt^2+xt^3+yt^4,\\
 f_3&=p^ct^3+zt^4, & f_4&=p^dt^4,
\end{align*}
where $a,b,c,d\ge0$ and the representatives satisfy
\begin{equation}\label{eq:hnfranges}
 0\le u<p^b,\quad 0\le v,x<p^c,\quad 0\le w,y,z<p^d.
\end{equation}
Let $A_p(a,b,c,d)$ count the multiplicatively closed lattices of this
type, and put $m=a+b+c+d$.

\Needspace{19\baselineskip}
\begin{lemma}\label{lem:closure}
The necessary and sufficient conditions for multiplicative closure are
\begin{equation}\label{eq:cone}
 b\le2a,\qquad c\le a+b,\qquad d\le a+c,\qquad d\le2b,
\end{equation}
together with the following three congruences. Define
\[
 T=2p^au-p^{2a-b}x.
\]
Then
\begin{align}
 T&\equiv0\pmod {p^c},\label{eq:T}\\
 p^ax+p^bu-p^{a+b-c}z&\equiv0\pmod {p^d},\label{eq:L}\\
 u^2+2p^av-p^{2a-b}y-(T/p^c)z&\equiv0\pmod {p^d}.
 \label{eq:Q}
\end{align}
\end{lemma}
\begin{proof}
Only $f_1^2,f_1f_2,f_1f_3,f_2^2$ can be nonzero.
The products $f_1f_3=p^{a+c}t^4$ and $f_2^2=p^{2b}t^4$ give
the last two inequalities in \eqref{eq:cone}.
Next,
\[
 f_1f_2=p^{a+b}t^3+(p^ax+p^bu)t^4.
\]
Subtracting $p^{a+b-c}f_3$ gives the inequality $c\le a+b$ and
\eqref{eq:L}. Finally,
\[
 f_1^2=p^{2a}t^2+2p^au\,t^3+(u^2+2p^av)t^4.
\]
Subtracting $p^{2a-b}f_2$ first requires $b\le2a$; subtracting
$(T/p^c)f_3$ next gives \eqref{eq:T} and \eqref{eq:Q}.
These calculations also prove sufficiency.
\end{proof}

Here is an exact local expression, valid at every prime:
\begin{equation}\label{eq:exactlocal}
 Z_{5,p}(s)=
 \sum_{\substack{a,b,c,d\ge0\\\text{\eqref{eq:cone} holds}}}
 A_p(a,b,c,d)p^{-s(a+b+c+d)},
\end{equation}
where $A_p$ is the finite count defined by \eqref{eq:hnfranges} and
\eqref{eq:T}--\eqref{eq:Q}.

For the estimates it is more convenient to let all six off-diagonal
entries range over $\Z_p$, with normalized Haar measure, and to denote
the measure of the three congruences by $\mu_p(a,b,c,d)$. Then
\begin{equation}\label{eq:measurecount}
 A_p(a,b,c,d)=p^{b+2c+3d}\mu_p(a,b,c,d).
\end{equation}
To justify the measure in \eqref{eq:measurecount}, fix a Hermite matrix
$M_0$ with the prescribed diagonal and off-diagonal entries
$u_0,v_0,w_0,x_0,y_0,z_0$. Every upper-triangular basis matrix with
the same diagonal and the same row lattice is uniquely $UM_0$, where
$U$ is upper unitriangular over $\Z_p$. Indeed the change-of-basis
matrix is integral and upper triangular, and its diagonal entries
are all $1$. Conversely every such $U$ preserves the row lattice.
Writing the entries of $U$ above the diagonal as $q_{ij}$, the
off-diagonal entries of $UM_0$ are
\begin{align*}
 u&=u_0+p^bq_{12}, &
 x&=x_0+p^cq_{23},\\
 v&=v_0+x_0q_{12}+p^cq_{13}, &
 y&=y_0+z_0q_{23}+p^dq_{24},\\
 w&=w_0+y_0q_{12}+z_0q_{13}+p^dq_{14}, &
 z&=z_0+p^dq_{34}.
\end{align*}
This affine map from $\Z_p^6$ to the six off-diagonal coordinates
has determinant
\[
 p^bp^cp^dp^cp^dp^d=p^{b+2c+3d}.
\]
Its image therefore has Haar measure $p^{-b-2c-3d}$. These images,
as $M_0$ ranges over Hermite representatives, partition the space
of triangular bases with the prescribed diagonal. Multiplicative
closure is constant on each image because it depends only on the
row lattice. Summing their measures proves \eqref{eq:measurecount}.
This is the elementary lattice-counting form of the $p$-adic
integral formalism of Grunewald--Segal--Smith \cite{GSS}.

\subsection{A uniform bound for all quintic diagonal types}\label{sec:quintic-uniform}
We combine two complementary estimates:
one counts the linear equations by their minors, and the other bounds
the fibers of the remaining quadratic expression. Their minimum controls
every relative size of the diagonal entries.

Set
\[
 \epsilon_p=v_p(2),\qquad e=\min(a+\epsilon_p,2a-b),
 \qquad h=\min(d,e).
\]
For fixed $u,x,z$ satisfying \eqref{eq:T}, integration over $v,y$ in
\eqref{eq:Q} has measure $p^{-(d-h)}$ if
\begin{equation}\label{eq:residual}
 u^2-(T/p^c)z\equiv0\pmod {p^h},
\end{equation}
and has measure zero otherwise. This follows because the image of
$(v,y)\mapsto 2p^av-p^{2a-b}y$ is exactly $p^e\Z_p$.

\begin{lemma}\label{lem:twoestimates}
Suppose \eqref{eq:cone} holds. Define
\begin{align*}
 \delta_p=\min\{&c+d,c+b,c+a,a+b,d+a+\epsilon_p,d+2a-b,\\
              &2a+v_p(3),2a+b-c+\epsilon_p,3a-c\}.
\end{align*}
Then
\begin{align}
 A_p(a,b,c,d)&\le p^{b+c+d+\delta_p+h},\label{eq:linearbound}\\
 A_p(a,b,c,d)&\le (h+1)p^{b+c+2d+\min(c+h,e)}.
 \label{eq:productbound}
\end{align}
\end{lemma}
\begin{proof}
To prove \eqref{eq:linearbound}, discard \eqref{eq:residual}. The two
linear congruences \eqref{eq:T} and \eqref{eq:L} define the kernel of
\[
 \Z_p^3\longrightarrow \Z_p/p^c\Z_p\oplus\Z_p/p^d\Z_p,
 \quad (u,x,z)\longmapsto
 (2p^au-p^{2a-b}x,\ p^bu+p^ax-p^{a+b-c}z).
\]
The cokernel has order $p^{\delta_p}$. To see this, adjoin the
columns $(p^c,0)^\intercal,(0,p^d)^\intercal$ to obtain
\[
 \begin{pmatrix}
  2p^a&-p^{2a-b}&0&p^c&0\\
  p^b&p^a&-p^{a+b-c}&0&p^d
 \end{pmatrix}.
\]
Its nine nonzero $2\times2$ minors, up to signs, are
\[
 \begin{gathered}
  3p^{2a},\quad 2p^{2a+b-c},\quad p^{3a-c},\quad
  p^{b+c},\quad 2p^{a+d},\\
  p^{a+c},\quad p^{2a-b+d},\quad p^{a+b},\quad p^{c+d}.
 \end{gathered}
\]
Their valuations are exactly the nine entries in the minimum
defining $\delta_p$.
The index of the column module is the greatest common divisor of
these minors, by Smith normal form. Thus the kernel measure is
$p^{-c-d+\delta_p}$. Combining this with $p^{-(d-h)}$ and
\eqref{eq:measurecount} gives \eqref{eq:linearbound}.

For \eqref{eq:productbound}, discard \eqref{eq:L} instead. A
unimodular linear change in $u,x$ writes $T=p^eU$, where $U$ is one
of two independent Haar coordinates. If $c>e$, condition
\eqref{eq:T} requires $U=p^{c-e}U'$ and has measure $p^{-(c-e)}$.
If $c\le e$, put $U'=U$. In either case $U'$ is Haar-uniform on
$\Z_p$ after imposing \eqref{eq:T}, and
\[
 T/p^c=p^{(e-c)_+}U',\qquad q_+=\max(q,0).
\]
For fixed $U'$ and the other coordinate, the measure of $z$ satisfying
\eqref{eq:residual} is at most
\[
 p^{-\max\{h-(e-c)_+-v_p(U'),0\}}.
\]
This estimate is valid regardless of the dependence of $u$ on $U'$.
For every integer $H\ge0$,
\begin{align*}
 \int_{\Z_p}p^{-\max\{H-v_p(U'),0\}}\,dU'
 &=\sum_{j=0}^{H-1}(1-p^{-1})p^{-j}p^{-(H-j)}+p^{-H}\\
 &=[1+H(1-p^{-1})]p^{-H}\le(H+1)p^{-H}.
\end{align*}
Taking $H=(h-(e-c)_+)_+$ and using
\[
 (c-e)_+ +(h-(e-c)_+)_+=(c+h-e)_+,
\]
we see that the joint measure of \eqref{eq:T} and
\eqref{eq:residual} is at most
\[
 (h+1)p^{-(c+h-e)_+}.
\]
Multiplication by $p^{-(d-h)}p^{b+2c+3d}$ gives an exponent of
\[
 b+2c+2d+h-(c+h-e)_+
   =b+c+2d+\min(c+h,e),
\]
which proves \eqref{eq:productbound}.
\end{proof}

\begin{proposition}\label{prop:uniform}
For every prime $p$ and every admissible type of total index exponent
$m=a+b+c+d$,
\begin{equation}\label{eq:uniform}
 A_p(a,b,c,d)\le4(m+2)p^{7m/5}.
\end{equation}
For odd $p$, the factor $4$ may be omitted.
Consequently
\begin{equation}\label{eq:coefficientbound}
 a_5(p^m)\le4(m+2)\binom{m+3}{3}p^{7m/5}.
\end{equation}
\end{proposition}
\begin{proof}
First suppose $p$ is odd. We bound the exponent in the smaller of
\eqref{eq:linearbound} and \eqref{eq:productbound}; their common
prefactor may be enlarged to $h+1$.

If $b\le a$, then $e=a$ and $h\le a$. The available exponent bounds
include
\[
 A=a+b+c+2d,\qquad F=a+2b+2c+d,\qquad C=3a+2b+d.
\]
Here $A$ follows from \eqref{eq:productbound}, $F$ from
$\delta_p\le b+c$, and $C$ from $\delta_p\le2a+b-c$.
If $c\le a$, then
\[
 \frac25 A+\frac35 F-\frac75m
 =\frac{-2a+b+c}{5}\le0.
\]
If $c\ge a$, then
\[
 \frac25 A+\frac35 C-\frac75m
 =\frac{4a+b-5c}{5}\le0.
\]
The minimum of two bounds is at most their weighted average.

If $b\ge a$, then $e=2a-b$. The corresponding three bounds are
\[
 B=2a+c+2d,\qquad G=3a+2c+d,\qquad J=5a+d.
\]
The last two use $\delta_p\le a+c$ and $\delta_p\le3a-c$.
Since $m\ge2a+c+d$, for $c\le a$ we have
\[
 \frac25 B+\frac35 G-\frac75(2a+c+d)=\frac{c-a}{5}\le0,
\]
and for $c\ge a$ we have
\[
 \frac25 B+\frac35 J-\frac75(2a+c+d)=a-c\le0.
\]
This proves the exponent bound $7m/5$ at every odd prime, including $3$.

At $p=2$, the bounds in the case $b\le a$ become $A+1,F+1,C+2$;
thus an extra factor at most $2^2=4$ suffices. In the case $b\ge a$,
the bounds $B,G,J$ remain valid without change. Finally $h+1\le m+2$.
Summing over at most $\binom{m+3}{3}$ diagonal types gives
\eqref{eq:coefficientbound}.
\end{proof}

In particular each individual local factor is holomorphic for
$\Rea s>7/5$. The prime-independent bound in
\eqref{eq:coefficientbound} is the estimate needed to control the
infinite tail of the global Euler product.

\subsection{The finite exceptional calculation}\label{sec:quintic-finite}
The gap between the uniform local exponent $7/5$ and the global
exponent $3/2$ makes a sufficiently long tail summable over primes.
We count the remaining initial diagonal types explicitly.

For $p\ge5$, set
\begin{align*}
 e_0&=\min(a,2a-b),\qquad h_0=\min(d,e_0),\\
 \delta_0&=\min(c+d,c+b,c+a,a+b,d+a,d+2a-b,
                       2a,2a+b-c,3a-c),\\
 E(a,b,c,d)&=\min\{b+c+d+\delta_0+h_0,
                   b+c+2d+\min(c+h_0,e_0)\}.
\end{align*}
Lemma \ref{lem:twoestimates} gives
\begin{equation}\label{eq:Ebound}
 A_p(a,b,c,d)\le(h_0+1)p^{E(a,b,c,d)}.
\end{equation}
For $1\le m\le10$, only the following eight types satisfy
$E\ge3m/2-1$. Their exact counts are also displayed. Write
$\rho_p(j)=\#\{r\bmod p^j:r^2+r-1\equiv0\pmod {p^j}\}$.
\begin{center}
\begin{tabular}{@{}ccl@{}}
\toprule
$m$ & $(a,b,c,d)$ & $A_p(a,b,c,d)$\\
\midrule
2 &(1,0,1,0)&$p^2$\\
3 &(1,1,0,1)&$p^3$\\
4 &(1,1,1,1)&$p^5$\\
5 &(1,1,1,2)&$p^5\{1+(p-1)\rho_p(1)\}$\\
6 &(2,1,1,2)&$p^8$\\
6 &(2,2,0,2)&$p^7$\\
8 &(2,2,1,3)&$p^{10}$\\
10&(2,2,2,4)&$p^{10}\{p^2+(p^2-p)\rho_p(2)\}$\\
\bottomrule
\end{tabular}
\end{center}
Appendix~\ref{app:finite} gives the exhaustive integer comparison
that produces this list.

We verify all eight counts, using the Hermite representatives from
\eqref{eq:hnfranges}.
\begin{enumerate}
\item For $(1,0,1,0)$, the entries $u,w,y,z$ vanish. The two entries
$v,x$ are arbitrary modulo $p$, giving $p^2$.
\item For $(1,1,0,1)$, one has $v=x=0$, and the final congruence
reduces modulo $p$ to $u^2=0$. Thus $u=0$, while $w,y,z$ are
arbitrary modulo $p$.
\item For $(1,1,1,1)$, the only nontrivial condition is
\[
 u^2-(2u-x)z=0\quad\text{in }\Fp.
\]
If $z=0$, there are $p$ choices, with $u=0$ and $x$ arbitrary.
If $z\ne0$, each $u$ determines a unique $x$, giving $p(p-1)$
choices. Hence there are $p^2$ choices for $u,x,z$ and $p^3$
independent choices for $v,y,w$.
\item For $(1,1,1,2)$, \eqref{eq:L} says
$z\equiv x+u\pmod p$. The residual condition is
\[
 x^2-ux-u^2\equiv0\pmod p.
\]
There are $1+(p-1)\rho_p(1)$ pairs $(u,x)$. Indeed, the pair with
$u=0$ must be $(0,0)$; for $u\ne0$ put $r=-x/u$.
For each pair there are $p$ lifts of $z$, $p^2$ choices of $(v,y)$
satisfying the final congruence modulo $p^2$, and $p^2$ choices of
$w$. The count follows.
\item For $(2,1,1,2)$, \eqref{eq:L} forces $u=0$, after which all
remaining conditions hold automatically. The entries $v,x$ each
have $p$ choices and $w,y,z$ each have $p^2$ choices.
\item For $(2,2,0,2)$, one has $v=x=0$, and the residual condition
is $u^2\equiv0\pmod {p^2}$. Thus $u$ has $p$ choices; $w,y,z$
each have $p^2$ choices.
\item For $(2,2,1,3)$, \eqref{eq:L} first gives
$u+x\equiv0\pmod p$. The final congruence modulo $p$ forces
$u\equiv0\pmod p$, hence $x=0$ in its chosen range. Write
$u=pU$ with $0\le U<p$. The residual congruence modulo $p^2$
is now automatic. Modulo $p^3$ the final condition is
\[
 U^2+2v-y-2Uz\equiv0\pmod p.
\]
There are $p^3$ choices of $(v,y)$, $p^3$ of $z$, $p^3$ of $w$,
and $p$ of $U$.
\item For $(2,2,2,4)$, one has
$z\equiv x+u\pmod {p^2}$, and the residual condition modulo
$p^2$ is $x^2-ux-u^2=0$. The pairs divisible by $p$ give $p^2$
solutions. If $u$ is a unit, putting $r=-x/u$ gives
$(p^2-p)\rho_p(2)$ solutions. If $u$ is divisible by $p$, the
congruence modulo $p$ forces $x$ to be divisible by $p$, so this
accounts for every pair. There are $p^2$ lifts of $z$, $p^4$
choices of $(v,y)$ satisfying the last congruence, and $p^4$
choices of $w$.
\end{enumerate}
The same eight counts in fact hold at $2$ and $3$ as well, although only
$p\ge5$ is needed in the Euler-product estimate.

\subsubsection{A quadratic diagonal family}

The exceptional types $(1,1,1,2)$ and $(2,2,2,4)$ belong to a
single family controlled by $x^2-ux-u^2=0$. Its third member,
$(3,3,3,6)$, will sharpen the estimate for the global remainder.

\begin{proposition}\label{prop:quadratic-family}
For every prime $p$ and integer $k\ge0$, put
\[
 \mathcal N_p(k)=\#\{(u,x)\in(\Z/p^k\Z)^2:
                    x^2-ux-u^2\equiv0\pmod {p^k}\}.
\]
Thus $\mathcal N_p(0)=1$.  Then
\begin{equation}\label{eq:quadratic-family-count}
 A_p(k,k,k,2k)=p^{5k}\mathcal N_p(k).
\end{equation}
Writing
\[
 \rho_p(j)=\#\{z\bmod p^j:z^2+z-1\equiv0\pmod {p^j}\},
 \qquad j\ge1,
\]
one has the formula, including $k=0$ with an empty sum,
\begin{equation}\label{eq:quadratic-family-shells}
 \mathcal N_p(k)=p^{2\lfloor k/2\rfloor}
 +(1-p^{-1})p^k
       \sum_{\substack{r\ge0\\2r<k}}\rho_p(k-2r).
\end{equation}
In particular,
\begin{equation}\label{eq:quadratic-family-cases}
 \mathcal N_p(k)=
 \begin{cases}
 p^k\bigl(1+k(1-p^{-1})\bigr),
     &p\ne5\text{ and }z^2+z-1\text{ has two roots modulo }p,\\
 p^{2\lfloor k/2\rfloor},
     &z^2+z-1\text{ has no root modulo }p,\\
 p^k,&p=5.
 \end{cases}
\end{equation}
The second case includes $p=2$.  Consequently
\begin{equation}\label{eq:quadratic-family-bound}
 A_p(k,k,k,2k)\le(k+1)p^{6k}
 \quad\text{for every }p,k.
\end{equation}
If $X$ is a formal variable and $Y=p^6X^5$, then
\begin{equation}\label{eq:quadratic-family-series}
 \sum_{k\ge0}A_p(k,k,k,2k)X^{5k}
 =\begin{cases}
 (1-Y/p)/(1-Y)^2,&\rho_p(1)=2,\\
 (1+Y/p)/(1-Y^2),&\rho_p(1)=0,\\
 (1-Y)^{-1},&p=5.
 \end{cases}
\end{equation}
These are contributions of the specified diagonal family to the local
factor, rather than formulas for the entire local factor.
\end{proposition}

\begin{proof}
The case $k=0$ is immediate.  Assume $k\ge1$.  In the Hermite basis
with $(a,b,c,d)=(k,k,k,2k)$, the variables $u,v,x$ range modulo $p^k$,
whereas $w,y,z$ range modulo $p^{2k}$.  The congruence
\eqref{eq:T} is automatic, since $T=p^k(2u-x)$.
The congruence \eqref{eq:L} is
\[
 z\equiv x+u\pmod {p^k}.
\]
For each pair $(u,x)$ it therefore gives exactly $p^k$ choices of
$z$.  Reduction of \eqref{eq:Q} modulo $p^k$ gives
\[
 u^2-(2u-x)(x+u)=x^2-ux-u^2\equiv0\pmod {p^k}.
\]
If this congruence fails, there is no lift.  If it holds, fix any
of the $p^k$ admissible $z$ and any of the $p^k$ values of $v$.
The unreduced last congruence is
\[
 p^ky\equiv u^2+2p^kv-(2u-x)z\pmod {p^{2k}}.
\]
Its right side is divisible by $p^k$, so it determines $y$ modulo
$p^k$ and allows exactly $p^k$ values modulo $p^{2k}$.  Finally,
$w$ has $p^{2k}$ arbitrary values.  Thus each admissible $(u,x)$
contributes $p^kp^kp^kp^{2k}=p^{5k}$ lattices.  This proves
\eqref{eq:quadratic-family-count}, without excluding any prime.

To count the quadratic solutions, we stratify by the common
valuation of $(u,x)$.  This is motivated by the homogeneity of the
quadratic form: dividing both coordinates by $p^r$ lowers the
required modulus by $p^{2r}$.  The pairs for which both coordinates
are divisible by $p^{\lceil k/2\rceil}$ all satisfy the equation;
there are $p^{2\lfloor k/2\rfloor}$ of them.

Every remaining solution has
\[
 r=\min\{v_p(u),v_p(x)\}<k/2.
\]
Here valuations of residue classes are truncated at $k$.
In this range one necessarily has $v_p(u)=r$: if $u/p^r$ were
zero modulo $p$ and $x/p^r$ a unit, the quadratic equation divided
by $p^{2r}$ would reduce to a nonzero square modulo $p$.
There are $(1-p^{-1})p^{k-r}$ choices of $u$ of valuation $r$.
For fixed such $u$, write $u=p^ru'$ and $x=p^rx'$, with
$u'$ a unit modulo $p^{k-r}$.  The change of coordinate
\[
 z=-x'/u'\pmod {p^{k-r}}
\]
is bijective and turns the equation into
\[
 z^2+z-1\equiv0\pmod {p^{k-2r}}.
\]
Each root modulo $p^{k-2r}$ has exactly $p^r$ lifts modulo
$p^{k-r}$.  Thus this valuation stratum contains
\[
 (1-p^{-1})p^{k-r}\,p^r\rho_p(k-2r)
   =(1-p^{-1})p^k\rho_p(k-2r)
\]
solutions.  The strata are disjoint and exhaustive, proving
\eqref{eq:quadratic-family-shells}.

For odd $p\ne5$, the discriminant is $5$, so the polynomial has
either zero or two roots modulo $p$.  Each root is simple: a common
zero with its derivative $2z+1$ would force $5=0$ modulo $p$.
For completeness, a root $z_j$ modulo $p^j$ has lifts
$z_j+p^jt$, $t\bmod p$, and
\[
 (z_j+p^jt)^2+(z_j+p^jt)-1
 \equiv z_j^2+z_j-1+p^jt(2z_j+1)\pmod {p^{j+1}}.
\]
The derivative is a unit, so exactly one $t$ gives a root.  Thus
$\rho_p(j)=\rho_p(1)$ for all $j\ge1$.  At $2$ there are no roots
modulo $2$, hence none modulo any higher power.  At $5$ the only
root modulo $5$ is $2$, and
\[
 (2+5t)^2+(2+5t)-1\equiv5\pmod {25}.
\]
Therefore $\rho_5(1)=1$ and $\rho_5(j)=0$ for $j\ge2$.

In the case of two roots, the sum in
\eqref{eq:quadratic-family-shells} is $2\lceil k/2\rceil$.
Substitution, separately for even and odd $k$, gives the first
line of \eqref{eq:quadratic-family-cases}.  With no roots only
the first term remains.  At $5$, when $k$ is even the sum is empty
of nonzero terms and the first term is $5^k$; when $k$ is odd
there is just the term $r=(k-1)/2$, giving
$5^{k-1}+(1-5^{-1})5^k=5^k$.
The bound \eqref{eq:quadratic-family-bound} follows immediately.
Finally, summing the first line uses
$\sum_{k\ge0}Y^k=(1-Y)^{-1}$ and
$\sum_{k\ge0}kY^k=Y(1-Y)^{-2}$.
In the second line the even terms are $Y^{2j}$ and the odd terms
are $Y^{2j+1}/p$; the last line is geometric.
These identities prove \eqref{eq:quadratic-family-series} as
formal power series.
\end{proof}

\begin{lemma}[Summability of the quintic remainder]
\label{lem:quintic-remainder}
For $p\ge5$, define the local Dirichlet series
\[
 R_p(s)=Z_{5,p}(s)-1-p^{2-2s}-p^{5-4s}-p^{8-6s}.
\]
It has nonnegative coefficients. For every $\sigma>19/13$,
\[
 \sum_{p\ge5}R_p(\sigma)<\infty.
\]
\end{lemma}

\begin{proof}
For $p\ge5$ the bound \eqref{eq:Ebound} applies, and
the finite comparison of integer expressions in
Appendix~\ref{app:finite} gives
\[
\begin{array}{c|rrrrrr}
 m&11&12&13&14&15&16\\ \hline
 \#\text{ admissible types}&108&136&165&202&242&290\\
 \max E&15&16&18&19&21&22
\end{array}
\]
At $m=15$, the maximum $21$ is attained only at $(3,3,3,6)$;
all other types have $E\le20$.  Proposition
\ref{prop:quadratic-family} improves the bound for this one type
to $A_p(3,3,3,6)\le4p^{18}$.  Thus the maximum sufficient
coefficient exponents, after making this replacement, are
\[
 15,\quad16,\quad18,\quad19,\quad20,\quad22
 \qquad(11\le m\le16).
\]
All implied constants here are independent of $p$: there are
finitely many types and $h_0+1\le m+1$.

For each of the six exponents, summation over primes is justified
when $m\sigma-E>1$, where $\sigma=\Rea s$.  Their thresholds are
\[
 \frac{16}{11},\quad\frac{17}{12},\quad\frac{19}{13},\quad
 \frac{10}{7},\quad\frac75,\quad\frac{23}{16}.
\]
Their maximum is $19/13$. For $m\le10$, the nonexceptional types
have maximum threshold $13/9$, by Appendix~\ref{app:finite}.
The five nondominant exceptional rows have bounds
$O(p^3)$, $O(p^6)$, $O(p^7)$, $O(p^{10})$, and $O(p^{12})$,
respectively, because $\rho_p(j)\le2$ for $p\ge5$.
Their thresholds are at most $7/5<13/9$.
Thus every retained term with $m\le10$ is prime-summable for
$\sigma>13/9$, which is weaker than the asserted condition.

It remains to control every larger index.  Write
$\sigma\ge\sigma_1>7/5$.  By \eqref{eq:coefficientbound},
\begin{align*}
 \sum_{m\ge17}a_5(p^m)p^{-m\sigma}
 &\le 4\sum_{m\ge17}(m+2)\binom{m+3}{3}
                         p^{-m(\sigma-7/5)}\\
 &\ll_{\sigma_1}p^{-17(\sigma-7/5)}.
\end{align*}
Indeed, after removing the first power $p^{-17(\sigma-7/5)}$,
the remaining polynomially weighted geometric series is bounded
by replacing $p^{-(\sigma-7/5)}$ with
$2^{-(\sigma_1-7/5)}<1$.  The prime sum of this bound converges
provided
\[
 \sigma>\frac75+\frac1{17}=\frac{124}{85}
              <\frac{19}{13}.
\]
The three subtracted monomials are the complete contributions of
the diagonal types
\[
 (1,0,1,0),\qquad (1,1,1,1),\qquad (2,1,1,2),
\]
in that order. Thus $R_p$ has nonnegative coefficients. The finite estimates and
the tail bound prove the asserted prime summability.
\end{proof}

\subsubsection{Extraction of the global factors}\label{sec:quintic-extraction}

For a local series $F(s)=\sum_{m\ge0}c_m p^{-ms}$, put
\[
 \|F\|_{p,\sigma}=\sum_{m\ge0}|c_m|p^{-m\sigma}.
\]
This coefficient norm is submultiplicative whenever both norms on
the right are finite. Lemma~\ref{lem:quintic-remainder}
gives
\[
 Z_{5,p}(s)=1+p^{2-2s}+p^{5-4s}+p^{8-6s}+R_p(s),
 \qquad
 \sum_{p\ge5}\|R_p\|_{p,\sigma}<\infty
 \quad(\sigma>19/13).
\]
We prove that
\begin{equation}\label{eq:Hproduct}
 H_5(s)=\prod_p(1-p^{2-2s})(1-p^{5-4s})(1-p^{8-6s})Z_{5,p}(s)
\end{equation}
has an absolutely convergent Dirichlet-series expansion in that
half-plane.

Let $H_{5,p}$ denote the $p$th factor of \eqref{eq:Hproduct}, and set
\[
 X_1=p^{2-2s},\quad X_2=p^{5-4s},\quad X_3=p^{8-6s},
 \qquad t_i=\|X_i\|_{p,\sigma}.
\]
For $p\ge5$, we have
\[
 H_{5,p}=(1-X_1)(1-X_2)(1-X_3)
             (1+X_1+X_2+X_3+R_p).
\]
In the part not involving $R_p$, the constant term is $1$ and
all terms of degree one in the $X_i$ cancel. Since $0<t_i<1$
for $\sigma>19/13$, submultiplicativity gives the uniform estimate
\begin{equation}\label{eq:localnorm}
 \|H_{5,p}-1\|_{p,\sigma}
 \ll (t_1+t_2+t_3)^2+\|R_p\|_{p,\sigma}.
\end{equation}
Indeed every remaining polynomial term has degree at least two,
and the norm of the coefficient multiplying $R_p$ is at most
$\prod_i(1+t_i)\le8$. The prime sums of $t_1^2,t_2^2,t_3^2$
converge for $\sigma>5/4,11/8,17/12$, respectively. By
$(t_1+t_2+t_3)^2\le3\sum_i t_i^2$, all of them are summable
in the half-plane under consideration. The two factors at $2,3$
have finite coefficient norms for $\sigma>7/5$, by
Proposition \ref{prop:uniform}.

Write $H_{5,p}(s)=\sum_{m\ge0}h_p(m)p^{-ms}$, with $h_p(0)=1$,
and define $h(n)=\prod_p h_p(v_p(n))$. The preceding bounds imply
\[
 \sum_{n\ge1}|h(n)|n^{-\sigma}
   =\prod_p\|H_{5,p}\|_{p,\sigma}<\infty
   \qquad(\sigma>19/13).
\]
The equality follows first for integers supported on a finite set
of primes and then by monotone convergence. This proves the
asserted absolute Dirichlet-series convergence of $H_5$.

The remainder estimate and the three displayed monomials show that
$\sum_p(Z_{5,p}(\sigma)-1)$ converges for $\sigma>3/2$.
Consequently \eqref{eq:totalfactor} first holds by absolutely
convergent Euler products in that half-plane and then gives the
asserted meromorphic continuation. At $s=3/2$ each local factor in
\eqref{eq:Hproduct} is $(1-p^{-1})^3 Z_{5,p}(3/2)>0$.
Absolute convergence makes their product nonzero. The three Riemann
zeta factors therefore give a pole of order exactly three. The
counting asymptotic will be proved in Section \ref{sec:global}.

\subsection{Exact enumeration of quintic cocyclic subrings}\label{sec:quintic-cc}
A cocyclic lattice is the kernel of a primitive additive character.
Multiplicative closure forces that character to be a unit at $t$,
so we normalize its value there to $1$. The resulting product equations
involve only two free coordinates after elimination.

\subsubsection{A cyclic quotient parametrization}
Fix $m\ge1$, and put $A=\Z/p^m\Z$. A cocyclic lattice $L\subset N$
of index $p^m$ is the kernel of a primitive (that is, surjective)
$\Z_p$-linear map $N\to A$,
unique up to multiplication by a unit of $A$.
If $L$ is closed under multiplication, its image modulo $p$ is a
three-dimensional subalgebra of $t\Fp[t]/(t^5)$. That subalgebra must
equal $t^2\Fp[t]/(t^5)$. In fact the first four powers of an element
with nonzero $t$ coefficient would span the
whole four-dimensional algebra. Thus every such kernel has a
unique normalized defining map
\begin{equation}\label{eq:character}
 \phi(t)=1,\quad \phi(t^2)=B,\quad \phi(t^3)=C,\quad
 \phi(t^4)=D,\qquad B,C,D\in pA.
\end{equation}
The kernel is generated by $p^mt,t^2-Bt,t^3-Ct,t^4-Dt$.
Checking their six possibly nonzero pairwise products gives
\begin{align}
 D-2BC+B^3&=0,\label{eq:cyc1}\\
 -BD-C^2+B^2C&=0,\label{eq:cyc2}\\
 D(B^2-C)&=0,\label{eq:cyc3}\\
 C(BC-2D)&=0,\label{eq:cyc4}\\
 D(BC-D)&=0,\label{eq:cyc5}\\
 BD^2&=0\label{eq:cyc6}
\end{align}
in $A$. Products with $p^mt$ impose no additional condition.
The first equation determines $D=2BC-B^3$, and the second becomes
\begin{equation}\label{eq:cycF}
 F(B,C):=C^2+B^2C-B^4=0.
\end{equation}
Modulo $F$, both \eqref{eq:cyc3} and \eqref{eq:cyc4} become
\begin{equation}\label{eq:cycG}
 G(B,C):=5B^3C-3B^5=0.
\end{equation}

\begin{lemma}\label{lem:cyclicvaluation}
The solutions of \eqref{eq:cyc1}--\eqref{eq:cyc6} are exactly the
following two disjoint classes, with $D=2BC-B^3$:
\begin{enumerate}
\item $v_p(B)\ge\ceil{m/4}$ and $v_p(C)\ge\ceil{m/2}$;
\item $r=v_p(B)$ satisfies
\[
 \ceil{m/5}\le r< m/4,
\]
and $C=B^2z$, where
\[
 z^2+z-1\equiv0\pmod {p^{m-4r}}.
\]
Here valuations of residue classes are truncated at $m$; the parameter
$z$ is considered modulo $p^{m-2r}$ in the second class.
\end{enumerate}
\end{lemma}
\begin{proof}
Take lifts of $B,C$ to $\Z_p$, choosing valuation $m$ for a zero
residue, and use the lift $D=2BC-B^3$. Valuation bounds at least $m$
then imply the required congruences. Put $r=v_p(B)$.
If $4r\ge m$, equation \eqref{eq:cycF} forces
$v_p(C)\ge\ceil{m/2}$: otherwise $C^2$ has strictly smaller
valuation than the other two terms and has valuation less than $m$.
Conversely these two divisibilities imply \eqref{eq:cycF}. If
$q=\min(v_p(C),2r)$, then $q\ge m/2$ and
$v_p(D)\ge r+q$. Hence \eqref{eq:cyc3}--\eqref{eq:cyc6} all hold:
their terms have valuations at least $r+2q$, $v_p(C)+r+q$,
$2r+2q$, and $3r+2q$, respectively, each at least $m$.

Suppose now that $4r<m$. In \eqref{eq:cycF}, comparison of valuations
forces $v_p(C)=2r$. Writing $C=B^2z$ gives
$z^2+z-1\equiv0\pmod {p^{m-4r}}$. Equation \eqref{eq:cycG}
becomes $B^5(5z-3)=0$. If $5r<m$, these two congruences would
imply both $z^2+z-1=0$ and $5z-3=0$ modulo $p$. This is impossible
at every prime because
\[
 25(z^2+z-1)=(5z-3)(5z+8)-1.
\]
Thus $5r\ge m$ is necessary. It is also sufficient: after
\eqref{eq:cycF}, the remaining expressions in
\eqref{eq:cyc3}--\eqref{eq:cyc6} have valuations at least
$5r,5r,6r,7r$, respectively. The condition $D\in pA$, as well as
$B,C\in pA$, holds in both classes. This proves the lemma.
\end{proof}

\subsubsection{Coefficients and rational functions}
Lemma \ref{lem:cyclicvaluation} gives, for every prime and $m\ge1$,
\begin{equation}\label{eq:cccoefficients}
 a_5^{\cc}(p^m)=p^{2m-\ceil{m/4}-\ceil{m/2}}
 +(1-p^{-1})
 \sum_{\ceil{m/5}\le r<m/4}\rho_p(m-4r)p^{m+r}.
\end{equation}
Indeed the first class gives the first term. In the second class
there are $(1-p^{-1})p^{m-r}$ choices of $B$ and
$p^{2r}\rho_p(m-4r)$ choices of $C$.

The root counts were established in the proof of
Proposition~\ref{prop:quadratic-family}: for $p\ne5$,
$\rho_p(j)=\rho_p$ for all $j\ge1$, while
$\rho_5(1)=1$ and $\rho_5(j)=0$ for $j\ge2$.

Grouping $m$ modulo $4$ shows
\begin{equation}\label{eq:ccfirstseries}
 1+\sum_{m\ge1}p^{2m-\ceil{m/4}-\ceil{m/2}}x^m
 =\frac{1+x+p^2x^2+p^3x^3}{1-p^5x^4}.
\end{equation}
For the second term of \eqref{eq:cccoefficients}, write $m=4r+j$.
The range is precisely $1\le j\le r$, and its generating series is
\begin{align}
 (1-p^{-1})\sum_{r\ge1}\sum_{j=1}^r
    \rho_p(j)p^{5r+j}x^{4r+j}
 &=\frac{1-p^{-1}}{1-p^5x^4}
    \sum_{j\ge1}\rho_p(j)(p^6x^5)^j.
 \label{eq:ccsecondseries}
\end{align}
Equations \eqref{eq:ccfirstseries}--\eqref{eq:ccsecondseries} prove
\eqref{eq:ccfactor} and \eqref{eq:ccfactor5}.

Define
\[
 H_5^{\cc}(s)=\prod_p(1-p^{2-2s})(1-p^{5-4s})Z_{5,p}^{\cc}(s).
\]
Put $x=p^{-s}$. The part of the adjusted local factor arising from
$P_p$ is
\[
 (1-p^2x^2)P_p(x)
 =1+x+(p^3-p^2)x^3-p^4x^4-p^5x^5.
\]
For $p\ne5$, the coefficient norm of the remaining term is at most
\[
 2(1+p^{2-2\sigma})\frac{p^{6-5\sigma}}{1-p^{6-5\sigma}}
 \ll_\sigma p^{6-5\sigma}\qquad(\sigma>7/5).
\]
Its prime sum converges. The nonconstant terms in the displayed
polynomial are prime-summable already for $\sigma>4/3$; at $5$ the
adjusted factor is a polynomial. As in
Section~\ref{sec:quintic-extraction}, expanding the local factors and
using their absolute coefficient norms proves absolute Dirichlet-series
convergence of $H_5^{\cc}$ for $\Rea s>7/5$.
For $\Rea s>3/2$, the original cocyclic series converges because its
coefficients are bounded by the total coefficients. Euler multiplication
therefore proves \eqref{eq:ccglobal} in that half-plane. The right side
then gives the stated continuation. At $s=3/2$ every adjusted local
factor is positive, so absolute convergence makes the product nonzero.
The two zeta factors give a pole of order exactly two.

\subsection{Elementary passage to the counting functions}\label{sec:global}

The following elementary sums determine the constants and error terms.
Let $b_2(n)$ and $b_3(n)$ be the Dirichlet coefficients of
\[
 \zeta(2s-2)\zeta(4s-5),\qquad
 \zeta(2s-2)\zeta(4s-5)\zeta(6s-8),
\]
respectively, and put $B_j(Y)=\sum_{n\le Y}b_j(n)$.

\begin{lemma}\label{lem:elementary}
For $Y\ge1$,
\begin{align*}
 B_2(Y)&=\frac1{12}Y^{3/2}\log Y+O(Y^{3/2}),\\
 B_3(Y)&=\frac1{144}Y^{3/2}(\log Y)^2
                   +O(Y^{3/2}\log(2Y)).
\end{align*}
\end{lemma}
\begin{proof}
Using $\sum_{i\le X}i^2=X^3/3+O(X^2)$ for $X\ge1$,
\begin{align*}
 B_2(Y)
 &=\sum_{j\le Y^{1/4}}j^5\sum_{i\le Y^{1/2}/j^2}i^2\\
 &=\frac{Y^{3/2}}3\sum_{j\le Y^{1/4}}\frac1j
                      +O\left(Y\sum_{j\le Y^{1/4}}j\right),
\end{align*}
which gives the first formula.

Similarly,
\begin{align*}
 B_3(Y)
 &=\sum_{j^4k^6\le Y}j^5k^8
              \sum_{i\le Y^{1/2}/(j^2k^3)}i^2\\
 &=\frac{Y^{3/2}}3\sum_{j^4k^6\le Y}\frac1{jk}
                     +O\left(Y\sum_{j^4k^6\le Y}jk^2\right).
\end{align*}
The error is $O(Y^{3/2}\log(2Y))$, since summing over $j$ bounds
it by a constant times $Y^{3/2}\sum_{k\le Y^{1/6}}k^{-1}$.
For the main harmonic sum, putting $K=Y^{1/6}$ gives
\begin{align*}
 \sum_{j^4k^6\le Y}\frac1{jk}
 &=\sum_{k\le K}\frac1k
       \left(\frac14\log Y-\frac32\log k+O(1)\right)\\
 &=\frac1{48}(\log Y)^2+O(\log(2Y)),
\end{align*}
because $\sum_{k\le K}k^{-1}=\log K+O(1)$ and
$\sum_{k\le K}(\log k)/k=\tfrac12(\log K)^2+O(1)$.
This gives the second formula.
\end{proof}

To finish Theorem~\ref{thm:total}, apply
Lemma~\ref{lem:convolution-transfer} to $b_3$ and the Dirichlet
coefficients of $H_5$, taking $\alpha=3/2$, $r=2$, and any
$19/13<\beta<3/2$. Lemma~\ref{lem:elementary} gives
$c=1/144$, so the leading constant is $H_5(3/2)/144$ and the
error is $O(B^{3/2}\log B)$.
For Theorem~\ref{thm:cc}, use $b_2$, $H_5^{\cc}$, $r=1$,
$c=1/12$, and $7/5<\beta<3/2$. The leading constant is
$H_5^{\cc}(3/2)/12$ and the error is $O(B^{3/2})$.
These positive asymptotics, together with convergence to the right
of $3/2$, prove that both convergence abscissae are exactly $3/2$.

\section{Cotype refinements in degrees four and five}\label{sec:ext-cotype}

We now attach the determinantal weights of Lemma~\ref{lem:smith-weight}
to the Hermite parametrizations in Sections~\ref{sec:quartic}
and~\ref{sec:quintic-closure}.
Fix a prime $p$ and write $N_n=N_{n,p}$.
For a full-rank $r\times r$ matrix $H$, let $\delta_j(H)$ be
the minimum valuation of its $j\times j$ minors, with
$\delta_0(H)=0$. Lemma~\ref{lem:smith-weight} gives
\begin{equation}\label{eq:ext-smith}
 \lambda_i=\delta_{r-i+1}(H)-\delta_{r-i}(H)
 \qquad(1\le i\le r).
\end{equation}
Thus Hermite diagonal valuations need not coincide with the invariant
exponents used in $\mathcal C_{n,p}$.

All the identities below are identities of formal power series.
They also hold absolutely when $\min_i\Re s_i>n-2$ locally and
when $\min_i\Re s_i>n-1$ in the global Euler product.  To justify
these sufficient domains, there are at most
$\binom{m+r-1}{r-1}p^{(r-1)m}$ lattices of index $p^m$ in rank
$r=n-1$, by Lemma~\ref{lem:row-hermite}. The number of subrings is
no larger.  Summing this bound first over
$m$ proves local convergence, and then summing the nonconstant
local factors over primes proves the stated global convergence.
These are sufficient domains, not claims of optimal convergence.

\begin{theorem}[Explicit quartic cotype sum]\label{thm:ext-four}
Let
\[
 \mathsf{H}_4=\begin{pmatrix}p^a&u&v\\0&p^b&x\\0&0&p^c\end{pmatrix},
 \qquad a,b,c\ge0,
 \qquad 0\le u<p^b,\quad0\le v,x<p^c.
\]
In the following sum retain exactly those matrices satisfying
\begin{equation}\label{eq:ext-four-closure}
 b\le2a,\qquad c\le a+b,\qquad
 2p^au-p^{2a-b}x\equiv0\pmod {p^c}.
\end{equation}
For each such matrix put $m=a+b+c$ and
\begin{align*}
 d_1&=\min\{a,b,c,v_p(u),v_p(v),v_p(x)\},\\
 d_2&=\min\{a+b,a+v_p(x),a+c,
          v_p(ux-p^bv),c+v_p(u),b+c\}.
\end{align*}
Then, at every prime,
\begin{equation}\label{eq:ext-four-cotype}
 \mathcal C_{4,p}(X_1,X_2,X_3)
  =\sum_{\substack{a,b,c,u,v,x\\\text{as above}}}
       X_1^{m-d_2}X_2^{d_2-d_1}X_3^{d_1}.
\end{equation}
\end{theorem}
\begin{proof}
The rows represent
$f_1=p^at+ut^2+vt^3$, $f_2=p^bt^2+xt^3$, and $f_3=p^ct^3$.
This is the triangular parametrization of Lemma~\ref{lem:quartic-hnf},
with the powers of $t$ and the basis rows written in increasing order.  The only products that can be nonzero are
\[
 f_1^2=p^{2a}t^2+2p^au\,t^3,\qquad
 f_1f_2=p^{a+b}t^3.
\]
The second lies in the row lattice precisely when $c\le a+b$.
Eliminating the $t^2$ coefficient of the first requires $b\le2a$;
the remaining $t^3$ coefficient gives the congruence in
\eqref{eq:ext-four-closure}.  Bilinearity then proves sufficiency.
The displayed $d_1$ is the minimum of the entry valuations.  The
six possibly nonzero $2$-minors are
\[
 p^{a+b},\quad p^ax,\quad p^{a+c},\quad ux-p^bv,
 \quad up^c,\quad p^{b+c}.
\]
Consequently $d_1=\delta_1(\mathsf{H}_4)$, $d_2=\delta_2(\mathsf{H}_4)$, and
$\delta_3(\mathsf{H}_4)=m$.  Equation \eqref{eq:ext-smith} proves the
claimed weight; uniqueness of Hermite representatives proves
that every lattice is counted exactly once.
\end{proof}

\begin{theorem}[Explicit quintic cotype sum]\label{thm:ext-five}
Let
\[
 \mathsf{H}_5=\begin{pmatrix}
 p^a&u&v&w\\0&p^b&x&y\\0&0&p^c&z\\0&0&0&p^d
 \end{pmatrix},
\]
where $a,b,c,d\ge0$, $0\le u<p^b$, $0\le v,x<p^c$, and
$0\le w,y,z<p^d$.  Retain precisely the matrices satisfying
\begin{gather*}
 b\le2a,\quad c\le a+b,\quad d\le a+c,\quad d\le2b,\\
 T=2p^au-p^{2a-b}x\equiv0\pmod {p^c},\\
 p^ax+p^bu-p^{a+b-c}z\equiv0\pmod {p^d},\\
 u^2+2p^av-p^{2a-b}y-(T/p^c)z\equiv0\pmod {p^d}.
\end{gather*}
Set $m=a+b+c+d$ and $d_j=\delta_j(\mathsf{H}_5)$ for $j=1,2,3$.
Then
\begin{equation}\label{eq:ext-five-cotype}
 \mathcal C_{5,p}(X_1,X_2,X_3,X_4)
  =\sum_{\substack{a,b,c,d,u,v,w,x,y,z\\\text{as above}}}
   X_1^{m-d_3}X_2^{d_3-d_2}X_3^{d_2-d_1}X_4^{d_1}.
\end{equation}
The matrix specifies all $\binom42^2$ minors used to compute $d_2$.
For a direct computation of $d_3$, its ten possibly nonzero minors are
\begin{gather*}
 p^{a+b+c},\quad p^{a+b}z,\quad p^a(xz-p^cy),
 \quad uxz-up^cy-p^bvz+p^{b+c}w,\\
 p^{a+b+d},\quad p^{a+d}x,\quad p^d(ux-p^bv),
 \quad p^{a+c+d},\quad p^{c+d}u,\quad p^{b+c+d}.
\end{gather*}
\end{theorem}
\begin{proof}
The product elimination establishing these conditions is the
quintic Hermite calculation above: the only products to check are
$f_1^2,f_1f_2,f_1f_3,f_2^2$.  For completeness their nonzero
coordinates are, respectively,
\[
 (p^{2a},2p^au,u^2+2p^av),\quad
 (p^{a+b},p^ax+p^bu),\quad p^{a+c},\quad p^{2b},
\]
starting in degrees $2,3,4,4$.  Eliminating in increasing degree
gives exactly the displayed conditions and proves both necessity
and sufficiency.  Expanding the $3$-minors gives the displayed
list.  Since $\delta_4(\mathsf{H}_5)=m$, equation \eqref{eq:ext-smith}
then gives the weight in \eqref{eq:ext-five-cotype}.
\end{proof}

Setting all $X_i=p^{-s}$ gives the unrestricted local functions.
Setting $X_2=\cdots=X_{n-1}=0$ retains precisely the cocyclic
terms, with the convention $0^0=1$.  These are exact cotype
extensions in degrees four and five. Their evaluation as closed
multivariable rational functions remains an open calculation.

\subsection{The normalized cotype integral}\label{sec:normalized-integral}
The $p$-adic lattice-counting method of Grunewald--Segal--Smith
\cite{GSS} replaces discrete representatives by a domain defined by
polynomial divisibility. Splitting
off the identity gives the following normalized integral over the
nilpotent summand.

In this subsection reset $d=n-1$. Let $\mathscr M_{n,p}$ be the set of upper triangular $d\times d$
matrices $M$ over $\Z_p$ with nonzero determinant whose rows, interpreted
in the basis $(t,\ldots,t^d)$, span a lattice closed under multiplication.
Give the triangular entries independent normalized additive Haar measure
$dM$. Write $D_0(M)=1$ and
\[
 D_j(M)=\max_{|I|=|J|=j}|\det M_{I,J}|_p\quad(1\le j\le d).
\]
All these quantities are positive on this domain.

\begin{proposition}\label{prop:cotype-integral}
For $\min_i\Rea s_i>d-1$,
\[
 \mathcal Z_{n,p}(\boldsymbol s)
 =\frac1{(1-p^{-1})^d}\int_{\mathscr M_{n,p}}
     \prod_{j=1}^d|m_{jj}|_p^{-j}
     \prod_{i=1}^d
       \left(\frac{D_{d-i+1}(M)}{D_{d-i}(M)}\right)^{s_i}\,dM.
\]
For $n=4,5$, the domains of this integral are specified explicitly
through their Hermite representatives by the closure conditions in
Theorems~\ref{thm:ext-four} and~\ref{thm:ext-five}. Direct row
elimination gives the equivalent conditions for arbitrary nonzero
diagonal entries.
\end{proposition}
\begin{proof}
Fix a Hermite representative $H$ with diagonal
$p^{a_1},\ldots,p^{a_d}$. All upper triangular integral bases for its
row lattice are exactly $UH$, where $U$ is upper triangular integral
with unit diagonal entries. Necessity follows because both $H$ and
$UH$ are bases of the same lattice; their change-of-basis matrix and
its inverse are integral and upper triangular. Conversely such a
$U$ preserves the lattice. This representation is unique.

The linear map $U\mapsto UH$ on the vector space of upper triangular
matrices has determinant $\prod_{j=1}^d(p^{a_j})^j$: in row $i$ its
diagonal factors are $p^{a_i},\ldots,p^{a_d}$. The domain of $U$
has measure $(1-p^{-1})^d$, so this orbit has measure
\[
 (1-p^{-1})^d p^{-\sum_jj a_j}.
\]
On the orbit, $|m_{jj}|_p=p^{-a_j}$, and all determinantal ideals
are constant. Lemma~\ref{lem:smith-weight} says that their ratios
give $p^{-\lambda_i}$. Thus the normalized integral over this orbit
is exactly $\prod_i p^{-s_i\lambda_i}$. The orbits partition the
domain. There are at most
$\binom{m+d-1}{d-1}p^{(d-1)m}$ Hermite lattices of index $p^m$;
this proves absolute convergence in the asserted local domain and
justifies summing the orbit integrals.
\end{proof}

\section{Lifting through the last annihilator}\label{sec:ext-lifting}

The last monomial $t^{n-1}$ annihilates $N_n$. This turns the
passage from degree $n-1$ to degree $n$ into a system of linear
congruences.

Let $n\ge3$, put $r=n-2$, and project
$\pi:N_n\longrightarrow N_{n-1}$.  Write $e=t^{n-1}$, so that
$\ker\pi=\mathbb Z_pe$ and $eN_n=0$.  Denote by
$\sigma:N_{n-1}\to N_n$ the additive section represented by
polynomials of degree at most $n-2$.
If $M\subseteq N_{n-1}$ is a closed full lattice with fixed
Hermite basis $g_1,\ldots,g_r$, uniquely write
\[
 g_i g_j=\sum_{k=1}^r c_{ij,k}g_k\quad\text{in }N_{n-1},
 \qquad c_{ij,k}\in\mathbb Z_p,
\]
and put
\[
 \gamma_{ij}=[t^{n-1}]\bigl(\sigma(g_i)\sigma(g_j)\bigr)
 \quad(1\le i\le j\le r).
\]
Thus $C_M=(c_{ij,k})$ is an $r(r+1)/2$ by $r$ matrix, and
$\gamma_M=(\gamma_{ij})$ is an explicitly computable column.

\begin{theorem}[Linear lifting recursion]\label{thm:ext-lifting}
Fix $M$ as above and an integer $a\ge0$.  The closed full lattices
$L\subseteq N_n$ with
\[
 \pi(L)=M,\qquad L\cap\mathbb Z_pe=p^a\mathbb Z_pe
\]
are in bijection with the solutions
\begin{equation}\label{eq:ext-lift-system}
 C_Mz\equiv\gamma_M\pmod {p^a},
 \qquad z\in(\mathbb Z_p/p^a\mathbb Z_p)^r.
\end{equation}
The solution $z$ gives the basis matrix
\begin{equation}\label{eq:ext-block}
 H(M,z,a)=\begin{pmatrix}H_M&\widetilde z\\0&p^a\end{pmatrix},
\end{equation}
where $\widetilde z$ consists of the representatives
$0\le\widetilde z_i<p^a$.  Its index is
$p^a[N_{n-1}:M]$, and its cotype is obtained from the minors of
\eqref{eq:ext-block} by \eqref{eq:ext-smith}.

More explicitly, choose Smith matrices $P,Q$ with
$PC_MQ=\operatorname{diag}(p^{e_1},\ldots,p^{e_\ell},0)$,
where $\ell=\operatorname{rank}_{\mathbb Q_p}C_M$ and
$0\le e_1\le\cdots\le e_\ell$; units are absorbed into $P,Q$.
Put $\eta=P\gamma_M$.  Solutions exist if and only if
\begin{equation}\label{eq:ext-compatibility}
 \eta_i\equiv0\pmod {p^{\min(a,e_i)}}\ (i\le\ell),
 \qquad \eta_i\equiv0\pmod {p^a}\ (i>\ell).
\end{equation}
When they exist, their number is
\begin{equation}\label{eq:ext-number-lifts}
 p^{a(r-\ell)+\sum_{i=1}^{\ell}\min(a,e_i)}.
\end{equation}
\end{theorem}
\begin{proof}
For a lattice $L$ with the specified image and intersection,
lift each $g_i$ to an element of $L$.  Its difference from
$\sigma(g_i)$ is some multiple $z_i e$.  Replacing the lift
changes $z_i$ by a multiple of $p^a$ and has no other effect.
Thus $L$ determines a unique $z\bmod p^a$.  Conversely the
vectors $\sigma(g_i)+\widetilde z_i e$ and $p^ae$ generate a
full lattice with precisely that image and intersection.  This
proves the bijection for lattices before imposing closure and
also proves the block matrix and index assertions.

Since $eN_n=0$, multiplication of two lifted basis vectors is
independent of $z$:
\[
 (\sigma(g_i)+\widetilde z_i e)(\sigma(g_j)+\widetilde z_j e)
   =\sum_k c_{ij,k}\sigma(g_k)+\gamma_{ij}e.
\]
Subtracting $\sum_k c_{ij,k}(\sigma(g_k)+\widetilde z_ke)$
leaves $(\gamma_{ij}-\sum_kc_{ij,k}\widetilde z_k)e$.
It lies in $L$ precisely when its coefficient is divisible by
$p^a$.  Products with $p^ae$ vanish.  Bilinearity therefore
makes \eqref{eq:ext-lift-system} necessary and sufficient.

Finally $z=Qw$ and multiplication by $P$ give
$p^{e_i}w_i\equiv\eta_i\pmod {p^a}$ for $i\le\ell$ and
$0\equiv\eta_i\pmod {p^a}$ for the remaining rows.  The first
congruence is soluble exactly under its condition in
\eqref{eq:ext-compatibility}; when soluble it has
$p^{\min(a,e_i)}$ solutions.  The other $r-\ell$ variables
are unrestricted.  Multiplication gives
\eqref{eq:ext-number-lifts}.
\end{proof}

In particular the unrestricted local function has the coefficientwise
recursion, absolutely convergent for $\Rea s>n-2$,
\[
 Z_{n,p}(s)=\sum_{\substack{M\subseteq N_{n-1}\\M^2\subseteq M}}
 [N_{n-1}:M]^{-s}\sum_{a\ge0}p^{-as}
   \#\{z\bmod p^a:C_Mz=\gamma_M\}.
\]
The corresponding cotype recursion assigns the full block-matrix
weight to each lift:
\begin{equation}\label{eq:ext-cotype-recursion}
 \mathcal C_{n,p}(\boldsymbol X)
 =\sum_{\substack{M\subseteq N_{n-1}\text{ full}\\M^2\subseteq M}}
   \sum_{a\ge0}\ 
   \sum_{\substack{z\in(\Z/p^a\Z)^r\\C_Mz\equiv\gamma_M\ (\mathrm{mod}\ p^a)}}
   \prod_{i=1}^{n-1}X_i^{\lambda_i(H(M,z,a))}.
\end{equation}
Here the exponents are obtained from the minors as in
\eqref{eq:ext-smith}. For a fixed total index exponent $m$, only
$a\le m$ and lattices $M$ of index at most $p^m$ are relevant,
so each coefficient is computed by a finite calculation.
The recursion starts with the zero-multiplication algebra $N_2=t\Z_p$,
whose lattices are $p^bt\Z_p$ and whose cotype series is
$(1-X_1)^{-1}$. It retains the multiplication constants and
last-degree product coefficients of $M$ in addition to its cotype.

\section{Two parameters for cocyclic subrings in every degree}
\label{sec:ext-universal-cyclic}

The products $(t^2-Bt)(t^j-b_jt)$ extend the quintic cyclic-kernel
calculation to every degree. They produce a second-order recurrence;
an addition identity then checks all the other products at once.

Define polynomials in $\mathbb Z[B,C]$ by
\begin{equation}\label{eq:ext-U}
 U_1=1,\quad U_2=B,\qquad
 U_{j+2}=B U_{j+1}+(C-B^2)U_j\quad(j\ge1).
\end{equation}
In particular $U_3=C$.

\begin{lemma}[Addition identity]\label{lem:ext-addition}
For all $i,j\ge1$,
\begin{equation}\label{eq:ext-addition}
 U_{i+j}=U_iU_{j+1}+U_jU_{i+1}-BU_iU_j.
\end{equation}
Also $U_j$ is homogeneous of weight $j-1$ when $B$ has weight
$1$ and $C$ has weight $2$.
\end{lemma}
\begin{proof}
For fixed $j$, both sides of \eqref{eq:ext-addition}, viewed as
sequences in $i$, obey the recurrence \eqref{eq:ext-U}.
At $i=1$ the identity is immediate from $U_1=1,U_2=B$.
At $i=2$ its right side is
$BU_{j+1}+(C-B^2)U_j=U_{j+2}$.  Induction proves the identity.
The weight assertion holds for $U_1,U_2$ and is preserved by
the recurrence, because both summands defining $U_{j+2}$ have
weight $j+1$.
\end{proof}

\begin{theorem}\label{thm:ext-universal-cyclic}
Let $n\ge4$, $m\ge1$, and $A=\mathbb Z/p^m\mathbb Z$.
There is a bijection between the cocyclic unital subrings of
$\mathbb Z_p[t]/(t^n)$ of index $p^m$ and the pairs
\begin{equation}\label{eq:ext-two-parameters}
 (B,C)\in(pA)^2,\qquad U_n(B,C)=U_{n+1}(B,C)=0\quad\text{in }A.
\end{equation}
For the corresponding nilpotent lattice $L$, its uniquely
normalized defining character is
\[
 L=\ker\phi,\qquad
 \phi(t)=1,\qquad\phi(t^j)=U_j(B,C)\quad(2\le j<n).
\]
Consequently, with $a_n^{\mathrm{cc}}(p^m)$ denoting the local
cocyclic coefficient,
\begin{equation}\label{eq:ext-general-cc-coefficient}
 a_n^{\mathrm{cc}}(p^m)
  =\#\{(B,C)\in(pA)^2:U_n(B,C)=U_{n+1}(B,C)=0\}.
\end{equation}
\end{theorem}
\begin{proof}
A lattice with cyclic quotient of order $p^m$ is the kernel of a
surjective $\Z_p$-linear map $\phi:N_n\to A$, unique up to multiplication
by a unit of $A$.  To normalize it, reduce $L$ modulo $p$.
The resulting subspace $(L+pN_n)/pN_n$ has codimension one in
$t\mathbb F_p[t]/(t^n)$ and is closed under multiplication.
If it contained an element $h$ with nonzero coefficient of $t$,
the vectors $h,h^2,\ldots,h^{n-1}$ would lie in it and be a
basis: their coefficient matrix is triangular with nonzero
diagonal.  This is impossible for a codimension-one subspace.
It must therefore be $t^2\mathbb F_p[t]/(t^n)$.  Hence
$\phi(t)$ is a unit and the other values lie in $pA$; there is
exactly one normalization with $\phi(t)=1$.

Write $b_1=1$, $b_j=\phi(t^j)$ for $2\le j<n$, and $b_j=0$
for $j\ge n$.  Put $B=b_2,C=b_3$.  The kernel is generated
over $\mathbb Z_p$ by $p^mt$ and
$h_j=t^j-\widetilde b_jt$ for $2\le j<n$, where the tildes
are arbitrary lifts.  Products with $p^mt$ have character
zero automatically.  For $2\le i,j<n$, direct multiplication
shows that the remaining closure conditions are exactly
\begin{equation}\label{eq:ext-general-kernel-products}
 b_{i+j}-b_i b_{j+1}-b_j b_{i+1}+B b_i b_j=0\quad\text{in }A.
\end{equation}

Taking $i=2$ gives
$b_{j+2}=Bb_{j+1}+(C-B^2)b_j$ for $2\le j<n$.
Together with $b_1=1,b_2=B,b_3=C$, the equations for
$2\le j\le n-3$ determine $b_j=U_j(B,C)$ through degree
$n-1$.  This interior range is empty for $n=4$, where the
same assertion already holds by the three initial values.
The equation at $j=n-2$ now says $U_n=0$; the one at $j=n-1$
says $U_{n+1}=0$.  This proves necessity.

Conversely take a pair satisfying \eqref{eq:ext-two-parameters}.
The recurrence implies $U_j=0$ in $A$ for every $j\ge n$.
For $j\ge2$, every monomial of $U_j$ has positive weight and
contains $B$ or $C$, so $U_j(B,C)\in pA$.  Define $\phi$ by
the indicated values.  It is primitive because $\phi(t)=1$.
The addition identity \eqref{eq:ext-addition}, including the
vanishing terms in degrees at least $n$, proves every equation
\eqref{eq:ext-general-kernel-products}.  Thus its kernel is
closed under multiplication.  The unique normalization and
the recovery $B=\phi(t^2),C=\phi(t^3)$ prove injectivity as
well as surjectivity.
\end{proof}

The first polynomials make the relation with the lower-rank
calculations explicit:
\begin{align*}
 U_4&=2BC-B^3,\\
 U_5&=C^2+B^2C-B^4,\\
 U_6&=3BC^2-2B^3C,\\
 U_7&=C^3+3B^2C^2-4B^4C+B^6.
\end{align*}
For $n=5$, reduction of $U_6$ modulo $U_5$ gives
$U_6\equiv-5B^3C+3B^5$; these are exactly the two residual
quintic equations already solved above.  For $n=6$ the exact
coefficient problem consists of the two explicit equations
\[
 BC(3C-2B^2)=0,\qquad
 C^3+3B^2C^2-4B^4C+B^6=0\pmod {p^m}.
\]
We do not assert an evaluated rational function or a sharp
counting asymptotic for this sextic problem.

\begin{corollary}[Uniform cocyclic bounds and limiting abscissa]
\label{cor:ext-abscissa}
For every $n\ge4$, every prime $p$, and $m\ge1$,
\begin{equation}\label{eq:ext-bounds}
 p^{\,2m-\lceil m/(n-1)\rceil-\lceil2m/(n-1)\rceil}
 \ \le\ a_n^{\mathrm{cc}}(p^m)\ \le\ p^{2m-2}.
\end{equation}
If $\alpha_n^{\mathrm{cc}}$ is the abscissa of convergence of
the global cocyclic Dirichlet series, then
\begin{equation}\label{eq:ext-alpha}
 2-\frac2{n-1}\le\alpha_n^{\mathrm{cc}}\le2,
 \qquad\lim_{n\to\infty}\alpha_n^{\mathrm{cc}}=2.
\end{equation}
The coefficients, and consequently the abscissae, are
nondecreasing with $n$.
\end{corollary}
\begin{proof}
There are $p^{2m-2}$ possible pairs in $(pA)^2$, giving the
upper bound.  For the lower bound take all pairs with
\[
 v_p(B)\ge\lceil m/(n-1)\rceil,
 \qquad v_p(C)\ge\lceil2m/(n-1)\rceil.
\]
Here a zero residue has truncated valuation $m$.
Every monomial $B^uC^v$ of $U_j$ has $u+2v=j-1$.
For these pairs its valuation is at least
$(u+2v)m/(n-1)$.  Therefore both $U_n$ and $U_{n+1}$ vanish
modulo $p^m$.  The number of the selected pairs is exactly
the lower bound in \eqref{eq:ext-bounds}.

For real $\sigma>2$, the upper bound gives
\[
 \sum_{m\ge1}a_n^{\mathrm{cc}}(p^m)p^{-m\sigma}
 \le \frac{p^{-\sigma}}{1-p^{2-\sigma}}.
\]
Summing over primes is finite, since the denominator is
bounded below by $1-2^{2-\sigma}>0$.  The Euler product of
these nonnegative local series then converges absolutely;
the identity with the global series follows from the
prime-by-prime lattice correspondence.  This proves
$\alpha_n^{\mathrm{cc}}\le2$.

On the other hand set $m=n-1$ in the lower bound, giving
$a_n^{\mathrm{cc}}(p^{n-1})\ge p^{2n-5}$.  The global series
at $\sigma=2-2/(n-1)$ therefore dominates
\[
 \sum_p p^{2n-5-(n-1)\sigma}=\sum_p\frac1p=\infty.
\]
For clarity, the last divergence follows from Euler's
argument: convergence of $\sum_p1/p$ would make
$\prod_p(1-1/p)^{-1}$ finite, whereas its partial products
dominate the partial sums of the divergent harmonic series.
Thus the lower bound for the abscissa follows, and the limit
is the squeeze consequence of the two bounds.

Finally the inverse image of a unital subring under
$\mathbb Z[t]/(t^{n+1})\to\mathbb Z[t]/(t^n)$ has the same
additive quotient as that subring.  Inverse image is injective
and preserves both index and cyclicity.  This proves
coefficientwise monotonicity and hence monotonicity of the
abscissae.  The same inverse-image observation preserves all
nontrivial cotype factors, adding one trivial factor.
\end{proof}

\appendix

\section{Finite comparisons and coefficient checks}\label{app:finite}
The numerical calculations given here are available from 
\begin{center}
\texttt{https://github.com/rtakloo/Chimni}
\end{center}
The quintic argument needs exact maxima over a finite set of diagonal
types. This appendix records that entire calculation, so its role in
the proof can be checked without an external data file. The loops use
only integer arithmetic; they are also an explicit enumeration
prescription that can be followed directly. The restrictions $a+b+c+d=m$ and \eqref{eq:cone} make it finite; every
admissible quadruple occurs exactly once. The test uses $2E\ge3m-2$
to avoid floating-point arithmetic.
\begin{lstlisting}[language=Python]
from fractions import Fraction

def diagonal_data(m):
    for a in range(m + 1):
        for b in range(min(2*a, m-a) + 1):
            for c in range(min(a+b, m-a-b) + 1):
                d = m-a-b-c
                if not 0 <= d <= min(a+c, 2*b):
                    continue
                e = min(a, 2*a-b)
                h = min(d, e)
                delta = min(c+d, c+b, c+a, a+b,
                            d+a, d+2*a-b, 2*a,
                            2*a+b-c, 3*a-c)
                E = min(b+c+d+delta+h,
                        b+c+2*d+min(c+h, e))
                yield (a,b,c,d), E

counts = [1, 3, 6, 11, 17, 27, 35, 50, 64, 87]
nexceptional = [0, 1, 1, 1, 1, 2, 0, 1, 0, 1]
thresholds = [(1,1), (1,1), (4,3), (5,4), (7,5),
              (4,3), (10,7), (11,8), (13,9), (7,5)]
exceptional = []
for m in range(1, 11):
    rows = list(diagonal_data(m))
    bad = [typ for typ, E in rows if 2*E >= 3*m-2]
    good = [E for typ, E in rows if 2*E < 3*m-2]
    assert len(rows) == counts[m-1]
    assert len(bad) == nexceptional[m-1]
    assert max(Fraction(E+1, m) for E in good) == \
           Fraction(*thresholds[m-1])
    exceptional.extend(bad)
assert sum(counts) == 301
assert exceptional == [
    (1,0,1,0), (1,1,0,1), (1,1,1,1), (1,1,1,2),
    (2,1,1,2), (2,2,0,2), (2,2,1,3), (2,2,2,4)]
\end{lstlisting}

For the extended comparison in Lemma~\ref{lem:quintic-remainder},
continue the same script with the following exhaustive integer check.
\begin{lstlisting}[language=Python]
expected_counts = [108, 136, 165, 202, 242, 290]
expected_maxima = [15, 16, 18, 19, 21, 22]
for m in range(11, 17):
    rows = list(diagonal_data(m))
    assert len(rows) == expected_counts[m-11]
    assert max(E for typ, E in rows) == expected_maxima[m-11]
    if m == 15:
        assert [typ for typ, E in rows if E == 21] == [(3,3,3,6)]
        assert max(E for typ, E in rows
                   if typ != (3,3,3,6)) == 20
\end{lstlisting}

There are $301$ admissible types with $1\le m\le10$. The following
table records their distribution. In its last column, the maximum
is taken over the nonexceptional types of the indicated total
exponent. Since $E$ is an upper bound for the exponent of $p$ in
\eqref{eq:Ebound}, the number $(E+1)/m$ is the threshold supplied
by that estimate for absolute summation over primes.
\begin{center}
\begin{tabular}{@{}rrrr@{}}
\toprule
$m$&Admissible types&Exceptional types&$\max (E+1)/m$\\
\midrule
1&1&0&$1$\\
2&3&1&$1$\\
3&6&1&$4/3$\\
4&11&1&$5/4$\\
5&17&1&$7/5$\\
6&27&2&$4/3$\\
7&35&0&$10/7$\\
8&50&1&$11/8$\\
9&64&0&$13/9$\\
10&87&1&$7/5$\\
\bottomrule
\end{tabular}
\end{center}

For coefficient checks in the second class of
Lemma~\ref{lem:cyclicvaluation}, the following symmetry reduces the
number of pairs that must be examined. Fix $m\ge1$ and put
$A=\Z/p^m\Z$. If $\alpha\in A^\times$, the
precomposition of the defining character with the automorphism
$t\mapsto\alpha t$, followed by normalization at $t$, sends
\[
 (B,C,D)\longmapsto(\alpha B,\alpha^2 C,\alpha^3 D).
\]
It preserves multiplicative closure of the kernel and is transitive
on the choices of $B$ with any fixed valuation $1\le r<m$.
For each such $r$, one may therefore set $B=p^r$, enumerate
$C\in pA$, put $D=2BC-B^3$, and test products of the three
kernel generators directly in $A[t]/(t^5)$. Multiplying the
result by $(p-1)p^{m-r-1}$ accounts for all $B$ of valuation $r$;
the case $B=0$ is counted separately. For example, \eqref{eq:cccoefficients} gives the first split contribution:
\[
 a_5^{\cc}(11^5)=21\cdot11^5=3382071.
\]
The ramified value is $a_5^{\cc}(5^5)=15625$; here
$\rho_5(2)=0$, whereas $\rho_{11}(1)=\rho_{11}(2)=2$.

The first coefficients of $Z_{5,p}$, obtained by Hermite enumeration
with linear lifting for the last column, are:
\begin{center}
\begin{tabular}{@{}crrrrrrr@{}}
\toprule
$p\backslash m$&0&1&2&3&4&5&6\\
\midrule
2&1&1&7&27&115&323&1411\\
3&1&1&13&76&589&2371&21325\\
5&1&1&31&306&5431&46681&815431\\
\bottomrule
\end{tabular}
\end{center}

\subsection{Supplementary checks}\label{app:independent}
The program
\texttt{verify\_chimni\_20261110\_131204\_CST.py} available from 
\begin{center}
\texttt{https://github.com/rtakloo/Chimni} 
\end{center}
checks finite coefficients independently by multiplying basis rows as
truncated polynomials and applying exact triangular division. It also
compares the stated cotype weights with integer minors, checks the
exceptional diagonal counts, and tests the character and lifting
constructions. A separate exact polynomial calculation checks the
quartic rational identities after clearing denominators.
The programs and their parameter ranges are supplied with the
verification record. These supplementary tests can detect arithmetic
and implementation errors; the assertions for arbitrary index follow
from the proofs in the main text. The proof-critical finite comparisons
are the exhaustive listings and tables printed above.

\end{document}